\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\def\EnglishOnly{1}
\usepackage[hmargin=23mm,top=24mm,bottom=24mm,headheight=15pt,headsep=8mm,footskip=10mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,tikz,fancyhdr,titlesec}
\definecolor{ink}{HTML}{183449}
\definecolor{accent}{HTML}{0C6461}
\definecolor{soft}{HTML}{DBEFEB}
\definecolor{muted}{HTML}{4B6472}
\usepackage[unicode,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={Newton Spectra and Counterexamples to the Hertling and Dimca Variance Conjectures},
 pdfauthor={Ma Yicen},pdfsubject={Brélivet–Hertling moments and local surface singularities}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.6em}{}
\titlespacing*{\section}{0pt}{15pt}{7pt}
\titlespacing*{\subsection}{0pt}{10pt}{4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\N}{\mathbb Z_{\ge 0}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}

\newcommand{\newsect}[1]{\clearpage\section{#1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\hd}[1]{\subsection{#1}}
\newcommand{\researchpart}[1]{\par\noindent{\sffamily\small\bfseries\color{accent}#1}\par\vspace{2pt}}
\newcommand{\groupsection}[2]{\clearpage\researchpart{#1}\section{#2}}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=0,bookmarksnumbered=true}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\res}[1]{\{#1\}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\small\color{accent} RESEARCH MANUSCRIPT \enspace / \enspace 5 DECEMBER 2026}\\[12pt]
{\LARGE\bfseries\color{ink} Newton Spectra and Counterexamples to the\\[3pt]
Hertling and Dimca Variance Conjectures}\\[6pt]
{\large\color{muted} Br\'elivet–Hertling moments and local surface singularities}\\[11pt]
{\large Ma Yicen}
\end{center}
\begin{abstract}
Varying one Newton intercept gives counterexamples to Hertling's local variance upper bound and Dimca's lower bound at infinity. The same seven monomials yield both signs in four variables. We prove a formula for the entire spectrum in each regime and determine the geometric genus of the local family. A second family violates the strong and weak Br\'elivet–Hertling moment conjectures. In four variables its first negative index is $\sqrt{7m}+O(1)$ for both parameters. The strong signs hold in every dimension for $w\le10/7$. All reduced plane curves satisfy the strong all-orders signs. We prove further positive results for a pure-power sum with one mixed monomial and for the weak moments of Yomdin–L\^e surfaces. In three variables we express the variance through Newton facets, common edges and coordinate sections. We prove the local bound for several infinite classes, including all admissible axial lifts of plane germs semiquasihomogeneous in the lifting coordinates. General local surfaces remain undecided.
\end{abstract}
\section{The two variance bounds and the Bernoulli moments}\label{sec:intro}
Write $d$ for the number of variables and $\mu$ for the number of spectral values, counted with multiplicities. Locally, $f:(\C^d,0)\to(\C,0)$ has an isolated critical point. Its shifted spectral numbers $\beta_i=\alpha_i+1$ are symmetric about $d/2$. We use the same center for the affine spectrum at infinity. Put
\[
 a_i=\beta_i-d/2,\quad w=\beta_{\max}-\beta_{\min},\quad V_2=\sum_i a_i^2,\quad
 \E=\frac{V_2}{\mu}-\frac{w}{12},\quad \Delta=-12\mu\E .
\]
Hertling \cite{H} predicts $\E\le0$ locally. Dimca \cite{Di,Binf} predicts $\E\ge0$ at infinity for weakly tame polynomials on $\C^d$. The spectrum and the meaning of $\mu$ must be specified before comparing signs.

Br\'elivet and Hertling \cite[Conjectures~1.3]{BH} define local Bernoulli moments by
\begin{equation}\label{eq:ber}
 \left(\frac{u/2}{\sinh(u/2)}\right)^\nu\sum_{i=1}^\mu e^{a_i u}
 =\sum_{k\ge0}\Gamma^{\mathrm{Ber}}_{2k}(f;\nu)\frac{u^{2k}}{(2k)!}.
\end{equation}
They conjecture $(-1)^k\Gamma^{\mathrm{Ber}}_{2k}(f;w)\ge0$ (strong) and
$(-1)^k\Gamma^{\mathrm{Ber}}_{2k}(f;d)>0$ (weak) for all $k\ge0$. Expansion gives
\begin{equation}\label{eq:link}
 \Gamma^{\mathrm{Ber}}_2(f;\nu)=V_2-\mu\nu/12,\qquad
 \Gamma^{\mathrm{Ber}}_2(f;w)=\mu\E(f).
\end{equation}
The strong test at order two is precisely the local variance inequality. The weak test at that order uses $d$ in place of $w$. Below, \emph{index} means $k$ and \emph{order} means $2k$.

\newsect{Main results}\label{sec:results}
\begin{theorem}[Two variance bounds]\label{thm:main}
For $N\ge2$, let
\begin{equation}\label{eq:F}
 f_N=t^N+t^3x^9y+t^2y^3z+tz^7x+x^{16}+y^4+z^8.
\end{equation}
For $N\ge17$ take the local Milnor spectrum at the origin. For $2\le N\le15$ take the spectrum at infinity on $\C^4$. In the first case the critical point is isolated. In the second the polynomial is tame. In each indicated regime,
\begin{equation}\label{eq:unified}
 \mu=189(N+9),\qquad \beta_{\min}=\tfrac12,\quad\beta_{\max}=\tfrac72,\qquad
 \E=\frac{N-16}{38304\,N(N+9)} .
\end{equation}
\end{theorem}
Thus the local upper bound fails for every $N\ge17$ and the global lower bound fails for every $2\le N\le15$. The intercept $16$ determines the reference simplex. No assertion about the seven-term polynomial at $N=16$ is needed.

\begin{center}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrr@{}}\toprule
Spectrum & $N$ & $\mu$ & $w$ & $V_2/\mu$\\\midrule
Local & $18$ & $5\,103$ & $3$ & $1/4+1/9\,307\,872$\\
At infinity & $15$ & $4\,536$ & $3$ & $1/4-1/13\,789\,440$\\
At infinity & $2$ & $2\,079$ & $3$ & $1/4-1/60\,192$\\ \bottomrule
\end{tabular}
\end{center}
\begin{theorem}[Bernoulli moments]\label{thm:mom}
For integers $d\ge4$ and $m\ge32$, the germ
\[
 H_{m,d}(t,y)=t^{2m}+t\sum_{j=1}^3 y_j^{m-1}+\sum_{j=1}^{d-1}y_j^m
\]
has an isolated critical point at zero. For each real $\nu$ there exists an index $k\ge1$ with $(-1)^k\Gamma^{\rm Ber}_{2k}(H_{m,d};\nu)<0$.
\end{theorem}
For $d=4$ the local variance bound holds strictly in this second family. At $m=32$ the first negative orders are $86$ at $\nu=w$ and $100$ at $\nu=4$. The asymptotic law for the first negative indices is Theorem~\ref{thm:scale}. A single eight-variable germ violates the strong inequality at order two and the weak inequality at a higher order (Corollary~\ref{cor:joint}).

\subsection*{How the two spectra are related}
At the origin the degree of a monomial is a minimum of linear forms. At infinity it is a maximum over a different polytope. In this family both degrees have the same piecewise description along the $t$ axis. A signed difference of two arithmetic progressions then transfers the projected local spectrum to either side. The sign in \eqref{eq:unified} comes from one missing copy of residue zero modulo $19$.

\clearpage
\subsection{What is proved for local surfaces}\label{sec:scope}
For $d=3$ the hypersurface has complex dimension two. The local target is $\Delta=\mu w-12V_2\ge0$. In this dimension we obtain positive results and a finite sign criterion. Throughout the Newton results the germ is convenient and Newton nondegenerate, and the origin is a critical point.

\smallskip\noindent
\begin{tabular}{@{}p{.245\linewidth}p{.695\linewidth}@{}}\toprule
Setting & Conclusion\\\midrule
Arbitrary compact facets & The exact $\Delta$ is an alternating sum over coordinate subspaces of volumes and jumps of the piecewise-linear degree (Theorem~\ref{thm:wall}).\\[5pt]
Common diagonal value & If all normalized compact facet forms take the same value $s\le1$ at $(1,1,1)$, then $\Delta\ge2(s-\sum_i1/A_i)$, with $A_i$ the intercepts (Theorem~\ref{thm:diag}).\\[5pt]
Mixed monomials & A single interior monomial below the pure-power simplex gives $\Delta>0$. Arbitrarily many terms $(xy)^p z^q$ also give $\Delta\ge0$ under the integral-intercept hypothesis (Theorems~\ref{thm:tetra}, \ref{thm:xy}).\\[5pt]
Lifts of plane germs & The least allowed intercept suffices for the sign test. Any base semiquasihomogeneous in the lifting coordinates satisfies the bound for every allowed intercept (Theorems~\ref{thm:adjacent}, \ref{thm:semi}).\\ \bottomrule
\end{tabular}

\smallskip
Corollary~\ref{cor:surfaceboundary} excludes $w\le10/7$, multiplicity two and ordinary tangent cones with only isolated $A_1,A_2,A_3$ points. The weak all-orders bound at parameter $3$ holds under the reduced-cone hypotheses of Corollary~\ref{yomdin:reducedy}. The local equality for quasihomogeneous germs is due to Hertling \cite{H}. Br\'elivet treats plane curves \cite{Bpolygon,B}. Known special classes also include trimodal singularities \cite{SWZ}. The calculations of Section~\ref{sec:experiments} test diagrams beyond our positive results. They leave the general surface inequality open in this work.

\subsection{Guide to the paper}
\noindent\begin{tabular}{@{}llr@{}}\toprule
Part & Contents & Page\\\midrule
I & \hyperref[sec:newton]{Newton spectra and the axial construction} & \pageref{sec:newton}\\
II & \hyperref[sec:projection]{Two variance counterexamples and the geometric genus} & \pageref{sec:projection}\\
III & \hyperref[sec:sumtest]{Higher moments and a simultaneous counterexample} & \pageref{sec:sumtest}\\
IV & \hyperref[sec:positive]{Positive moments, tangent cones and spectral width} & \pageref{sec:positive}\\
V & \hyperref[sec:wall]{Local surfaces and the limits of the construction} & \pageref{sec:wall}\\
Appendices & \hyperref[sec:check]{Exact spectral, Jacobian and moment checks} & \pageref{sec:check}\\
\ifdefined\EnglishOnly\else
D, E & \hyperref[sec:priorwidth]{Chinese proofs for the width and tangent-cone bounds} & \pageref{sec:priorwidth}\\
Summary & \hyperref[sec:zh]{Chinese overview of the results} & \pageref{sec:zh}\\
\fi
\bottomrule
\end{tabular}

\smallskip
The statements for infinite families are proved analytically. The accompanying exact calculations check individual spectra, numerical constants and the scope of the finite searches. They share the cited identifications of spectra with Newton filtrations.
\groupsection{I \enspace / \enspace THE NEWTON CONSTRUCTION}{The local spectrum as a lattice sum}\label{sec:newton}
For the shifted exponents $\beta_i$ of Section~\ref{sec:intro}, write $\Sp_f(T)=\sum_i T^{\beta_i}$. They lie in $(0,d)$ and are symmetric about $d/2$. This shift leaves the spectral width and the variance unchanged.

Let $\Gamma_+(f)$ be the convex hull of the exponent vectors in $f$ plus the nonnegative orthant. Convenience means that $\Gamma_+(f)$ meets each coordinate axis. Newton nondegeneracy means that, on each compact face, the sum of the terms on that face has no critical point in the torus $(\C^*)^d$. Under these conditions the critical point is isolated \cite{K}. Normalize the linear form $L_F$ of each compact facet $F$ to be one on $F$. Put
\[
 D_f(v)=\min_F L_F(v),\qquad
 h(v)=\#\{j:v_j=0\},\qquad
 b_d(v;T)=(-T)^{h(v)}(1-T)^{d-h(v)} .
\]

\begin{lemma}\label{lem:lattice}
For a convenient Newton-nondegenerate singularity,
\begin{equation}\label{eq:orthant}
 \Sp_f(T)=\sum_{v\in\N^d} b_d(v;T)\, T^{D_f(v)}.
\end{equation}
The series converge for $0<T<1$ and have locally finite rational exponents.
\end{lemma}
\begin{proof}
Saito identifies the shifted spectrum with the graded dimensions of the Jacobian algebra for the filtration assigning to $z^a$ the degree $D_f(a+\one)$ \cite{Sa,NS}. The closed-cone formula of Steenbrink, proved in \cite[Thm.~2.1, (2.1.3)]{NS}, reads
\begin{equation}\label{eq:closed}
 \Sp_f(T)=\sum_C (-1)^{d-\dim C}(1-T)^{k(C)}
               \sum_{v\in C\cap\N^d}T^{D_f(v)} .
\end{equation}
Here $C$ runs over the cones from the origin over all compact faces, including the zero cone. The number $k(C)$ is the size of the coordinate support of $C$. In the cited notation, $\widehat q_\sigma=(1-T)^{\dim C}p_\sigma$, where $p_\sigma$ is the inner sum. This yields the power $k(C)$ in \eqref{eq:closed}. The formula permits nonsimplicial facets.

For clarity, fix $v$ and a coordinate set $J\supseteq\supp(v)$. In the fan restricted to the orthant of $J$, the cones with support exactly $J$ are those not contained in its boundary. The sum of $(-1)^{|J|-\dim C}$ over these cones containing $v$ is $1$. Indeed, intersect a sufficiently small open ball about $v$ in $\mathbb R^J$ with the open orthant. Take the ball disjoint from all cones missing $v$. The intersection has compactly supported Euler characteristic $(-1)^{|J|}$. It is partitioned by the relative interiors of precisely these cones, and each piece is open convex in its span with Euler characteristic $(-1)^{\dim C}$. This also holds for $J=\varnothing$ with a single point.

The weight of $v$ in the sum over closed cones is therefore
\[
 \sum_{J\supseteq\supp(v)}(-1)^{d-|J|}(1-T)^{|J|}
 =(1-T)^{d-h(v)}\big((1-T)-1\big)^{h(v)} .
\]
All the facet forms have positive coefficients, giving absolute convergence and local finiteness.
\end{proof}

\newsect{Moving one Newton intercept}\label{sec:axis}
\subsection{The affine formula at infinity}
For a polynomial $f$ on $\C^d$, use the polytope $P_\infty=\operatorname{conv}(\{0\}\cup\supp f)$. Convenience means that every axis meets this polytope away from zero. Nondegeneracy at infinity requires that on each face missing the origin the face polynomial have no critical point in $(\C^*)^d$. These two conditions imply tameness in the sense of Broughton \cite{TT}, hence weak tameness \cite[Sec.~2]{Binf}. In this case $\mu$ is the sum of the Milnor numbers at the finite critical points.

For the facets missing the origin take $L_F=1$ on the facet and $L_F\le1$ on the polytope. Then $D_\infty=\max_F L_F$ on the orthant. Douai \cite[Thms.~3.2, 4.2 and Prop.~4.4]{Do} gives the affine spectrum at infinity by inclusion-exclusion of toric Newton series. The polytope for each coordinate restriction $J$ is the corresponding section of $P_\infty$. Its degree is the restriction of $D_\infty$. Thus
\begin{equation}\label{eq:inf}
 \Sp_\infty(f;T)=\sum_{J\subseteq\{1,\ldots,d\}}(-1)^{d-|J|}(1-T)^{|J|}
          \sum_{v\in\N^J} T^{D_\infty(v)}
 =\sum_{v\in\N^d}b_d(v;T)T^{D_\infty(v)}.
\end{equation}
Here $\N^J$ means nonnegative integral vectors supported in $J$. The alternating sum over $J$ is essential. The unrestricted toric series alone need not be symmetric about $d/2$.

\subsection{An axial lift of a local spectrum}
Let $d=b+1$ and $g(y)=\sum_{v\in A}c_v y^v$ be a convenient Newton-nondegenerate plane or higher-dimensional germ with a critical point at zero. The following construction also applies to $b=1$. Assume $0\notin A$. Choose $m\ge2$ and positive integer divisors $\lambda_j$ of $m$. Require $q_j=m/\lambda_j\ge2$ and
\[
 p(v)=\sum_{j=1}^b\lambda_j v_j\le m\quad(v\in A),\qquad q_j e_j\in A\quad(1\le j\le b).
\]
Let $\Theta$ be the local shifted spectrum of $g$, with multiplicities. Define
\[
 F_N(t,y)=t^N+\sum_{v\in A}c_vt^{m-p(v)}y^v,\qquad
 S_B=\sum_{j=1}^{B-1}T^{j/B},\qquad U_B^\rho=\sum_{j=1}^{B}T^{(j-\rho)/B}.
\]
\begin{theorem}[Axial spectrum formula]\label{thm:axis}
For $N>m$ assume local Newton nondegeneracy of $F_N$ and use its spectrum at zero. For $2\le N<m$ assume Newton nondegeneracy at infinity and use its affine spectrum at infinity. With $\rho_\theta=\{m\theta\}$, the selected spectrum is
\begin{equation}\label{eq:axis}
 S_m\prod_{j=1}^b S_{q_j}+
    \sum_{\theta\in\Theta}T^\theta(U_N^{\rho_\theta}-U_m^{\rho_\theta}).
\end{equation}
In particular $\mu=(m-1)\prod_j(q_j-1)+(N-m)\mu_g$.
\end{theorem}

\clearpage
\subsection{The change of supporting facet}\label{sec:axesproof}
Put $D=D_g$, $H(u)=mD(u)-p(u)$ and $L_0(a,u)=(a+p(u))/m$. The points $q_j e_j$ force every facet form of $g$ to dominate $p/m$ coordinatewise, so $H\ge0$. For each such form set
\[
 L_{F,N}(a,u)=\frac{a+p(u)}{N}+\left(1-\frac{m}{N}\right)L_F(u).
\]
\begin{lemma}\label{lem:height}
In the respective regimes of Theorem~\ref{thm:axis} the degree on the orthant is
\begin{equation}\label{eq:height}
 D_N(a,u)=
 \begin{cases}
 (a+p(u))/m,&0\le a\le H(u),\\
 D(u)+(a-H(u))/N,&a\ge H(u).
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Write $\widetilde v=(m-p(v),v)$ and $P_N=(N,0)$. The form $L_0$ equals one on all lifts and $N/m$ at $P_N$. The form $L_{F,N}$ equals one at $P_N$ and on the lifts of $F$. At every other lift its value is at least one if $N>m$ and at most one if $N<m$.

For coverage, take $u=\sum_v d_vv$ in the cone over $F$, with $d_v\ge0$ and $v$ its vertices. Then $\sum d_v=D(u)$ and $(H(u),u)=\sum d_v\widetilde v$. Interpolation with $(0,u)$, a nonnegative combination of the lifted pure powers, gives the cone below this height. Addition of a nonnegative multiple of $P_N$ gives the cone above. This covers the entire orthant even when a lower cone has zero height. Taking the local minimum or the global maximum therefore yields \eqref{eq:height}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:axis}]
Use \eqref{eq:orthant} or \eqref{eq:inf} as appropriate. Substitution of $L_0$ alone gives the product in \eqref{eq:axis} since $-T+(1-T)\sum_{i\ge1}T^{i/B}=S_B$. The difference is confined to $a>H(u)$. Along that part of a vertical line use, for $B=N,m$,
\[
 (1-T)\sum_{\substack{a\in\N\\ a>H(u)}}T^{(a-H(u))/B}
       =U_B^{\{H(u)\}}.
\]
When $H(u)$ is integral the first exponent is $1/B$. Integrality of $p(u)$ gives $\{H(u)\}=\{mD(u)\}$. Each term in $b_b(u;T)T^{D(u)}$ has exponent $\theta=D(u)+l$ for some integer $l$, hence keeps the same residue. Collecting by exponent now uses the local spectrum of $g$ in both regimes. At $T=1$ each pair of progressions contributes $N-m$.
\end{proof}
The reference product is the spectrum of the pure powers at intercepts $m,q_1,\ldots,q_b$. Only the combined coefficients of \eqref{eq:axis} are spectral multiplicities. Its individual differences are signed.

\newsect{Second moments and cyclic residues}\label{sec:residues}
Write $B_2(r)=r^2-r+1/6$. Let $V_{2,g}$ be the second moment centered at $b/2$ and let $V_{2,0}$ denote that of the reference product, centered at $(b+1)/2$. Set
\[
 C_m(g)=\sum_{\theta\in\Theta} B_2(\{m\theta\}).
\]
\begin{prop}\label{prop:moment}
The axial construction satisfies
\begin{equation}\label{eq:axmoment}
 V_2=V_{2,0}+(N-m)\big(V_{2,g}+\mu_g/12\big)
              +(1/N-1/m)C_m(g).
\end{equation}
If $V_{2,0}/\mu_0=w/12$ and $V_{2,g}/\mu_g+1/12=w/12$, where $w$ is the width of the selected spectrum and $\mu_0$ the mass of the reference product, then $\mu\E=(1/N-1/m)C_m(g)$.
\end{prop}
\begin{proof}
For $c=\theta-b/2$, direct summation gives
\begin{equation}\label{eq:squares}
 \sum_{i=1}^{B}\left(c+\frac{i-\rho}{B}-\frac12\right)^2
 =B\left(c^2+\frac1{12}\right)+c(1-2\rho)+\frac{B_2(\rho)}{B}.
\end{equation}
Taking the difference for $B=N,m$ cancels the linear term at every $\theta$. The mass formula in Theorem~\ref{thm:axis} gives the last assertion.
\end{proof}
The width in this criterion is the actual width. In the surface problem below, a shift of one endpoint can outweigh a negative residue sum.

\subsection{A parity effect for cyclic principal parts}
For integer exponents $a_i\ge2$ take weights $v_i>0$ with $a_i v_i+v_{i+1}=1$ cyclically. For an isolated cyclic principal part $\sum y_i^{a_i}y_{i+1}$, the semiquasihomogeneous spectrum formula \cite[(1.6.1)]{HI} gives the multiset $\Theta_v$ of $\sum j_i v_i$, $1\le j_i\le a_i$. Indeed the numerators $1-T^{1-v_i}$ can be permuted to give $1-T^{a_i v_i}$.
\begin{lemma}\label{lem:res}
Suppose all $mv_i$ have the same reduced denominator $R>1$. Write $M=\prod_i a_i$ and $\epsilon=(-1)^b$. Every residue $r/R$, $0\le r<R$, occurs $(M-\epsilon)/R$ times in $\{m\Theta_v\}$, with $\epsilon$ extra copies at zero. Thus
\[
 6C_m(g)=\epsilon+(M-\epsilon)/R^2 .
\]
\end{lemma}
\begin{proof}
For $0<h<R$, put $z_i=\exp(2\pi\ii h m v_i)\ne1$. Then $z_i^{a_i}=z_{i+1}^{-1}$. The character sum $\prod_i z_i(1-z_i^{a_i})/(1-z_i)$ equals $\epsilon$. Fourier inversion gives the multiplicities. Use $\sum_{r=0}^{R-1} B_2(r/R)=1/(6R)$.
\end{proof}
For odd $b$ the sum is negative when $R^2>M+1$. For even $b$ it is positive. The surface results in Section~\ref{sec:semibase} go beyond this parity test.
\groupsection{II \enspace / \enspace VARIANCE AT ZERO AND AT INFINITY}{The seven-term polynomial}\label{sec:projection}
The six monomials of $f_N-t^N$ have degree $m=16$ for the integer weights $(1,1,4,2)$. Set
\[
 g=x^9y+y^3z+z^7x+x^{16}+y^4+z^8,\qquad p(u)=u_x+4u_y+2u_z .
\]
Write $A,B,C,X,Y,Z$ for the six exponents of $g$, in this order. Their lifts to four variables are $\widetilde v=(m-p(v),v)$. Let $P_N=(N,0,0,0)$. The purpose of the projection is to locate, over each $u$, the height at which the governing facet of $f_N$ changes.

\begin{center}
\begin{minipage}[c]{.43\textwidth}
\centering
\begin{tikzpicture}[scale=.9, line join=round, every node/.style={inner sep=2pt,font=\small}]
\coordinate (X) at (0,0);\coordinate (Y) at (5.8,0);\coordinate (Z) at (1.2,3.6);
\coordinate (A) at (.58,0);\coordinate (B) at (4.65,.9);\coordinate (C) at (1.05,3.15);
\fill[soft] (A)--(B)--(C)--cycle;
\draw[ink,thick] (X)--(Y)--(Z)--cycle;
\draw[accent,thick] (A)--(B)--(C)--cycle;
\foreach \j in {A,B,C,X,Y,Z} \fill[ink] (\j) circle (1.65pt);
\node[below left] at (X) {$X$}; \node[below right] at (Y) {$Y$};
\node[above] at (Z) {$Z$};\node[below] at (A) {$A$};
\node[above right] at (B) {$B$};\node[left] at (C) {$C$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}\centering
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}llr@{}}
\toprule
Facet & Coefficients of $L_F$ & $|\det|$\\
\midrule
$ABC$ & $(3,11,5)/38$ & $190$\\
$ABY$ & $(1/12,1/4,1/4)$ & $36$\\
$ACX$ & $(1/16,7/16,15/112)$ & $112$\\
$BCZ$ & $(1/8,7/24,1/8)$ & $24$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
\noindent{\small\color{muted}\textbf{Figure 1.} Section of the fan of $g$ by $u_x+u_y+u_z=1$. Each label denotes a ray. The determinants use the three original exponent vectors of each facet.}\par

Each listed linear form is one on its three vertices and strictly larger on the other three. The four triangles in the section cover the orthant of rays, so the list is exhaustive. All their vertex columns are independent. This also proves nondegeneracy of $g$, since any torus critical point would give a linear dependence with nonzero monomial values as coefficients.

\subsection{The local and outer facets}
For $N>16$ the six lifts form a compact facet with equation $L_0=1$. Four other compact facets join $P_N$ to the respective triples in the table. For $2\le N<16$ the same lists, with the changed $P_N$, give the five facets missing the origin of the polytope at infinity. In the latter case the value of each corresponding form $L_{F,N}$ is strictly less than one on the other three lifts. Lemma~\ref{lem:height} shows that no further facet is required in either case.

The four determinants involving $P_N$ have absolute values $190N,36N,112N,24N$. Thus on each such facet, and each of its subfaces, the columns are independent. The remaining facet carries the same six-term polynomial for all $N\ne16$. We check its nondegeneracy with all coefficients equal to one.
\clearpage\subsection{Nondegeneracy of the six-term facet}\label{sec:nd}
The six lifted columns in the order $A,B,C,X,Y,Z$ form the matrix
\[
 M=\begin{pmatrix}
 3&2&1&0&0&0\\
 9&0&1&16&0&0\\
 1&3&0&0&4&0\\
 0&1&7&0&0&8
 \end{pmatrix}.
\]
The absolute values of its four-column minors, in lexicographic order and divided by $32$, are
\[
 25,\ 15,\ 5,\ 6,\ 28,\ 18,\ 42,\ 4,\ 6,\ 48,\ 26,\ 12,\ 2,\ 32,\ 16 .
\]
Thus any proper face of the six-point facet has at most three columns, which are independent. Indeed, four columns on such a face would have affine dimension at most two.

\subsubsection*{An obstruction to a torus critical point}
At a torus critical point of the face polynomial, the vector of values of its six monomials lies in $\ker M$ by logarithmic differentiation. Divide by the first value. The normalized tuple must be
\[
  (1,s,w_*,x_*/8,y_*/4,z_*/8),\qquad
  \begin{array}{ll}
    w_*=-3-2s, & x_*=s-3,\\
    y_*=-1-3s, & z_*=21+13s .
  \end{array}
\]
The integer vectors $(2,-2,-2,-1,1,2)$ and $(0,-8,16,-1,6,-13)$ lie in $\ker M$ and each has coordinate sum zero. Raising the six normalized values to these respective powers and multiplying therefore gives one in both cases. Clearing denominators gives
\[
 P=y_*z_*^2-32s^2w_*^2x_*=0,\qquad
 Q=2^{30}w_*^{16}y_*^6-s^8x_*z_*^{13}=0.
\]
Here is a short coprimality certificate. The leading coefficient of $P$ is $-128$. Over $\mathbb F_{13}$ its monic associate is $p_*=s^5+3s^3+3s^2-5s-6$. Direct polynomial reduction gives
\begin{align*}
 Q &\equiv 2s^4-3s^2-4s+4 \pmod{p_*},\\
 (2s^3-4s^2+2s+5)\, Q &\equiv 1 \pmod{p_*}.
\end{align*}
Any primitive common factor of positive degree over the integers would retain its degree modulo $13$, since its leading coefficient divides $-128$. The certificate excludes such a factor, so $P$ and $Q$ have no common complex root.

This proves the required Newton nondegeneracy on each side. The pure powers give convenience, and the origin is critical. For $N>16$, Kouchnirenko's theorem \cite{K} gives isolation there. For $2\le N<16$, the criterion in Section~\ref{sec:axis} gives tameness on $\C^4$. The algebraic certificate for the shared facet is identical in both regimes.

\clearpage
\subsection{The full spectrum and its variance}\label{sec:finite}\label{sec:variance}
Define the multiset of $189$ exponents
\begin{equation}\label{eq:theta}
 \Theta=\{(3i+11j+5k)/38:\ 1\le i\le9,\quad 1\le j\le3,\quad 1\le k\le7\}.
\end{equation}
\begin{prop}\label{prop:finite}
In the regimes of Theorem~\ref{thm:main}, with $\rho_\theta=\{16\theta\}$, the selected spectrum is
\begin{equation}\label{eq:finite}
 S_{16}^2 S_4 S_8 + \sum_{\theta\in\Theta} T^\theta
                     (U_N^{\rho_\theta}-U_{16}^{\rho_\theta}).
\end{equation}
\end{prop}
\begin{proof}
With weights $v=(3,11,5)/38$ the weight-one part of $g$ is $x^9y+y^3z+z^7x$. Its critical point is isolated. In the torus this follows from the determinant $190$, and if one variable vanishes the partial derivatives force the others to vanish. The pure powers have higher weights. The formula
\[
 \Sp_g(T)=\prod_{i=1}^3 T^{v_i}\frac{1-T^{1-v_i}}{1-T^{v_i}}
\]
reduces to \eqref{eq:theta} by the cyclic relations with exponents $(9,3,7)$. Theorem~\ref{thm:axis} now applies. In particular, \eqref{eq:inf} identifies the result independently on the side $N<16$.
\end{proof}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
At $T=1$ formula \eqref{eq:finite} gives $\mu=15^2\cdot3\cdot7+189(N-16)=189(N+9)$. The first product has least exponent $1/2$. Every term in the correction has exponent greater than $\min\Theta=1/2$. Symmetry gives the other endpoint $7/2$.

The variance of $S_B$ is $(1-2/B)/12$. Independence gives variance $1/4$ for the reference product. Its counterpart on $\Theta$ is
\[
 \frac{3^2(9^2-1)+11^2(3^2-1)+5^2(7^2-1)}{12\cdot38^2}=\frac16.
\]
Since $1/6+1/12=1/4=w/12$, Proposition~\ref{prop:moment} gives
\begin{equation}\label{eq:remainder}
 V_2-\mu w/12=(1/N-1/16)\sum_{\theta\in\Theta}B_2(\{16\theta\}).
\end{equation}
Now $16v=(24,88,40)/19$. Lemma~\ref{lem:res} gives ten copies of every residue except nine at zero. Hence $C_{16}=10/(6\cdot19)-1/6=-3/38$. The right-hand side of \eqref{eq:remainder} is $3(N-16)/(608N)$. Dividing by $189(N+9)$ proves \eqref{eq:unified}.
\end{proof}
At $N=18$, $\Delta=-1/152$. At $N=15$, $\Delta>0$. These are violations of opposite bounds in different spectral settings. The local result also violates the strong moment inequality at order two by \eqref{eq:link}.

\newsect{The geometric genus of the local family}\label{sec:genus}
The low end of the local spectrum also determines the geometric genus. In our shifted convention $p_g(f)=\#\{i:\beta_i\le1\}$. Saito's spectral counting question, as formulated by Almir\'on and Schulze \cite[Question~3]{AS}, asks for $p_g<\mu/d!$ when $d\ge3$. The variance excess in Theorem~\ref{thm:main} does not force this inequality to fail.
\begin{prop}\label{prop:genus}
For every $N\ge17$,
\begin{align}
 p_g(f_N)&=118+\sum_{\substack{\theta\in\Theta\\\theta\le1}}
                  \lfloor(N-16)(1-\theta)\rfloor,\label{eq:pg}\\
 p_g(f_{N+38})&=p_g(f_N)+151,\qquad p_g(f_N)<\mu(f_N)/24.\nonumber
\end{align}
\end{prop}
\begin{proof}
The low exponents of the reference product correspond to positive integers satisfying $i+j+4k+2l\le16$, with $i,j<16$, $k<4$, $l<8$. Their count is
\[
 \sum_{\substack{1\le k<4,\ 1\le l<8\\16-4k-2l\ge2}}\binom{16-4k-2l}{2}=118.
\]
For $\theta>1$ neither progression contributes. Otherwise the number of terms at most one in $T^\theta U_B^{\{16\theta\}}$ is $\lfloor B(1-\theta)+\{16\theta\}\rfloor$. The subtracted progression has $B=16$ and its floor argument is an integer. Taking the difference gives \eqref{eq:pg}.

Group the contributing triples in \eqref{eq:theta} by their middle index as follows.
\begin{center}
\begin{tabular}{@{}crr@{}}\toprule
$j$ & Triples with $3i+11j+5k\le38$ & Sum of $38-3i-11j-5k$\\\midrule
$1$ & $18$ & $133$\\
$2$ & $5$  & $18$\\
$3$ & $0$  & $0$\\
\bottomrule\end{tabular}
\end{center}
As the denominators divide $38$, increasing $N$ by $38$ adds the last column sum. Also
\[
 p_g(f_N)\le118+\frac{151}{38}(N-16)
 <\frac{4725}{24}+\frac{189}{24}(N-16)=\frac{\mu(f_N)}{24}.
\]
The strict comparison holds at the reference intercept and the first slope is smaller.
\end{proof}
For instance $p_g(f_{17})=118$ and $p_g(f_{18})=119$. This proposition addresses the spectral counting question only on the specified infinite family.
\newsect{Local variance via a homogeneous tangent cone}\label{sec:ordinary}
The same residue count can produce a counterexample without the Newton calculation in Sections~\ref{sec:newton}–\ref{sec:finite}. Here one uses the Saito–Steenbrink formula for a power of a general linear form added to a homogeneous cone \cite{SS,Ca}.

\begin{prop}\label{prop:ordinary}
Let $m=118$ and set
\[
 h=t^{22}x^{95}y+t^{48}y^{69}z+t^9z^{108}x
   +c_1x^{118}+c_2y^{118}+c_3z^{118}.
\]
Take general complex coefficients $c_i$, a sufficiently general linear form $\ell$ and sufficiently small $\varepsilon\ne0$. For each integer $N>118$, the germ $h+\varepsilon\ell^N$ has an isolated critical point at zero, with
\[
 \mu=117^4+707940(N-118),\quad w=4-\frac8{118},\quad
 \E=\frac{2}{71\mu}\left(\frac1{118}-\frac1N\right)>0.
\]
\end{prop}
\begin{proof}
In $\mathbb P^3$ the linear system spanned by the sum of the three mixed monomials and the three pure powers has base locus $\{[1:0:0:0]\}$. By Bertini's smoothness theorem a general member is smooth away from this point. Rescaling gives the asserted form of $h$. In the chart $t=1$ the weight-one principal part at the point is $x^{95}y+y^{69}z+z^{108}x$. The weights and their multiples by $m$ are
\[
 v=\frac{(565,782,499)}{54457},\qquad
 mv=\frac{(1130,1564,998)}{923}.
\]
Here $v_1+v_2+v_3=4/m$ and each $m v_i>1$. The principal part is isolated by the same cyclic derivative and determinant argument used for $g$. The point is the unique singular point of the projective surface. Its local shifted spectrum is $\Theta_v$ in Lemma~\ref{lem:res}, with $(a_1,a_2,a_3)=(95,69,108)$ and $|\Theta_v|=707940$.

By \cite[Thm.~6.1 in the arXiv version]{Ca}, the perturbed germ is isolated and its shifted spectrum is
\[
 S_m(T)^4+\sum_{\theta\in\Theta_v}T^\theta
             \big(U_N^{\{m\theta\}}(T)-U_m^{\{m\theta\}}(T)\big).
\]
Indeed, in the cited convention the local number is $\theta-1$ and the product of two indices adds one to their sum. Shifting the output by one gives exactly the progressions displayed above. The cardinality gives the stated $\mu$. Since $\min\Theta_v=4/m$, the endpoints are $4/m$ and $4-4/m$ in the shifted convention.

The local variance is $(3-8/m)/12$ by quasihomogeneous equality and invariance of the semi-weighted-homogeneous spectrum. Adding $1/12$ gives $w/12$. The product $S_m^4$ also has variance $w/12$. Hence \eqref{eq:remainder} applies with $m$ in place of $16$. The common reduced denominator is $923$ and $(707940+1)/923=767$. The Bernoulli sum is therefore $(767/923-1)/6=-2/71$, proving the claim.
\end{proof}

For example, $N=119$ gives $\mu=188096661$ and $\E=1/93764492638551$. The construction uses two arithmetic conditions. The equality $v_1+v_2+v_3=4/m$ makes the leading variance terms cancel. The inequality $a_1a_2a_3+1<R^2$ makes the Bernoulli sum negative.

\groupsection{III \enspace / \enspace BERNOULLI MOMENTS}{A spectral test for a negative signed moment}\label{sec:sumtest}
With $R(x)=x/\sin x$, define the centered spectral sum and its Bernoulli generating function by
\[
 V_f(x)=\sum_{i=1}^{\mu}e^{2\ii a_i x}=\sum_{i=1}^{\mu}\cos(2a_i x),
 \qquad F_\nu(x)=R(x)^\nu V_f(x).
\]
The second expression for $V_f$ uses spectral symmetry. Substitution of $2\ii x$ in \eqref{eq:ber} gives
\[
 [x^{2k}]F_\nu(x)=\frac{4^k}{(2k)!}(-1)^k\Gamma^{\rm Ber}_{2k}(f;\nu).
\]
Take the logarithm of $R$ that vanishes at zero. Since $R$ has no zeros or poles in $|x|<\pi$, this branch is analytic there and its Taylor series converges throughout the disk. Nonnegative even coefficients would imply $F_\nu(x)\ge\mu$ on $0<x<\pi$. In this interval $R(x)^\nu>0$. Thus a single negative value of $V_f$ works for every real exponent.

\subsection{A second local family}\label{sec:momgerm}
For the spectrum calculation write $d=b+1$, $b\ge3$, $m\ge3$, $q=m-1$ and $N=2m$. Set
\[
 G_{m,b}(t,y)=t^N+\sum_{j=1}^b(ty_j^q+y_j^m).
\]
Here $G_{m,3}=H_{m,4}$ in Theorem~\ref{thm:mom}. The germ $H_{m,d}$ for $d>4$ is obtained by adding pure powers in disjoint variables. We also use $G_{8,7}$ for a lower-order example.
\subsubsection*{Isolation and the projective tangent cone}
At a critical point, $y_j^{q-1}(qt+my_j)=0$. With $l$ nonzero coordinates among the $y_j$, the remaining equation is $Nt^{N-1}+l(-qt/m)^q=0$. For $l=0$ this gives the origin. For each $l>0$ the nonzero solutions stay a positive distance from the origin. The degree-$m$ part defines a projective hypersurface with just one singular point, $[1:0:\cdots:0]$, by the same equations with the term $Nt^{N-1}$ deleted. In the $t=1$ chart the coordinates $y_j(1+y_j)^{1/q}$ reduce the local equation to the Fermat polynomial of degree $q$.
\subsubsection*{Newton nondegeneracy}
There is a pure power on each axis. On any compact face, a variable $y_j$ occurring in just one of its two terms yields a nonzero partial derivative on the torus. If all the $y_j$ that occur do so in pairs, their supporting weights equal that of $t$, so $t^N$ is absent. At a zero of all the $y_j$ derivatives, the $t$ derivative is a sum of identical nonzero terms. The face with only $t^N$ is also nondegenerate. This proves convenience and Newton nondegeneracy.
\par
\hd{The signed progression formula}
On the base take $g(y)=\sum_j(y_j^q+y_j^m)$. The terms $y_j^q$ are its isolated Fermat principal part. Its Newton facets are nondegenerate. Thus the base spectrum consists of
\[
 \theta=(i_1+\cdots+i_b)/q,\qquad 1\le i_j<q,\qquad
 \rho=\{\theta\}=\{m\theta\}.
\]
All sums over $\theta$ here count ordered tuples. Taking every $\lambda_j=1$ in Theorem~\ref{thm:axis} gives
\begin{equation}\label{eq:spectrum}
 \Sp_{G_{m,b}}=S_m^d+\sum_\theta T^\theta\big(U_N^\rho-U_m^\rho\big),
 \qquad \mu=q^d+m(q-1)^b .
\end{equation}
Explicitly, if $s=\sum u_j$, the two facet forms are $(a+s)/m$ and $a/N+(N-1)s/(Nq)$. They agree at $a=s/q$. In a direct summation over $u_j$ the residue $i\ne0$ gives $(1-T)\sum_{l\ge0}T^{l+i/q}=T^{i/q}$. The zero residue gives $-T+(1-T)\sum_{l\ge1}T^l=0$. This explains the range $1\le i_j<q$.

One can also replace $t^N$ by $\varepsilon\ell^N$ for small $\varepsilon\ne0$ and a general linear form $\ell$ with nonzero $t$ coefficient. Every resulting degree-$N$ term involving $y$ has both weights strictly greater than one. Nondegeneracy and the Newton spectrum are unchanged. The Saito–Steenbrink formula \cite[Thm.~6.1]{Ca} gives the same \eqref{eq:spectrum} by the projective tangent-cone description above.
\section{A finite Fourier expansion}\label{sec:fourier}
Take $0<x<\pi$. Define
\[
 L_c(x)=\frac{\sin((1-1/c)x)}{\sin(x/c)},\qquad
 P_B^\rho(x)=e^{\ii(1-2\rho)x/B}\frac{\sin x}{\sin(x/B)} .
\]
For integer $c$ and $B$ the ratios extend across the removable singularities by their finite exponential sums. Substitute $T^u=e^{2\ii u x}$ in \eqref{eq:spectrum} and multiply by $e^{-\ii dx}$. Summing the two geometric progressions gives
\begin{equation}
 V_G=L_m^d+\sum_\theta e^{\ii(2\theta-b)x}(P_N^\rho-P_m^\rho). \label{eq:geometric}
\end{equation}
\hd{Positive Fourier weights}
For $h=0,\ldots,q-1$, set
\[
 \begin{aligned}
 A_h&=\frac1q\sum_{l=0}^{q-1}e^{2\pi\ii hl/q}(P_N^{l/q}-P_m^{l/q})\\
 &=\frac{\sin x}{q}\left(\cot\frac{x/N-\pi h}{q}
                             -\cot\frac{x/m-\pi h}{q}\right).
 \end{aligned}
\]
Indeed, for $P_B$ alone its transform is $(\sin x)/q$ times
$\cot((x/B-\pi h)/q)+\ii$. The imaginary terms cancel. There is no pole of the cotangent between the two arguments, so $A_h>0$. Inversion at residue zero and $N=2m$ give
\[
 \sum_h A_h=P_N^0-P_m^0
   =\sin x\big(\cot(x/(2m))-\cot(x/m)\big)
   =\frac{\sin x}{\sin(x/m)} .
\]
\hd{A negative summand}
In Fourier inversion $e^{-2\pi\ii h\rho}=e^{-2\pi\ii h\theta}$, so the sum in \eqref{eq:geometric} factors over the $b$ indices. Its single-index factor is
\[
 D_h=\sum_{i=1}^{q-1}e^{\ii(2i/q-1)x-2\pi\ii hi/q}
 =(-1)^hL_q(x-\pi h)=\sin x\cot\frac{x-\pi h}{q}-\cos x .
\]
Consequently,
\begin{equation}
 V_G=L_m^d+\sum_{h=0}^{q-1} A_h D_h^b,\qquad D_1=-L_q(\pi-x). \label{eq:fourier}
\end{equation}
Reducing the cotangent arguments modulo $\pi$ into $(0,\pi)$, the smallest is $x/q$. Monotonicity gives $D_h\le D_0=L_q(x)\le L_m(x)$. If $b$ is odd, \eqref{eq:fourier} implies
\begin{equation}
 V_G\le L_m^b\left(L_m+\frac{\sin x}{\sin(x/m)}\right)
              -A_1 L_q(\pi-x)^b. \label{eq:Fourier-bound}
\end{equation}
Here the other weights were bounded above in sum by the full sum of the positive weights.

\section{The negative value and exact examples}\label{sec:peak}
\begin{proof}[Proof of Theorem~\ref{thm:mom}]
Take $b=3$, $m\ge32$, $\delta=\pi/(4m)$ and $x=\pi-\delta$. We have $x/\pi>0.99$ and $\delta,x/m<0.1$. For $0<u<0.1$, the inequalities $u-u^3/6\le\sin u\le u$ imply $0.99u<\sin u\le u$. It follows that
\[
 L_m(x)\le1+m\delta/x<1.26,\qquad
 \frac{\sin x}{\sin(x/m)}<0.26,\qquad L_q(\delta)>0.99(m-2).
\]
For the first bound, use $L_m=\sin x\cot(x/m)-\cos x$ and $\cot(x/m)\le m/x$. For the second, use $\sin x=\sin\delta\le\delta$ and $\sin(x/m)>0.99x/m$. The third follows by applying the two sine bounds to the numerator and denominator of $L_q(\delta)$. Moreover,
\[
 A_1=\frac{\sin x}{q}\int_{(\pi-x/m)/q}^{(\pi-x/(2m))/q}
          \frac{du}{\sin^2u}\ge\frac{x\sin x}{2m\pi^2}>\frac{0.98}{8m^2},
\]
since the integrand is at least $q^2/\pi^2$. In \eqref{eq:Fourier-bound} this gives
\[
 V_G(x)<1.26^3\cdot1.52-\frac{0.98}{8m^2}\big(0.99(m-2)\big)^3
 \le -\frac{4785935301}{51200000000}<-0.09 .
\]
The last bound uses $m=32$, since $(m-2)^3/m^2$ is increasing for $m>2$. All terminating decimals in these bounds denote exact rationals. This proves the theorem in four variables. By Thom–Sebastiani \cite[(2.24)–(2.26)]{BH}, each additional pure $m$th power multiplies $V_f$ by $L_m(x)>0$. Isolation is preserved because the added summands have isolated critical points in their own variables.
\end{proof}
\hd{A lower-order example}
For $G_{8,7}$ use the same $x=\pi-\pi/(4m)$ with $m=8$. Then $x/\pi>0.9$ and $0.9u<\sin u\le u$ for $0<u<0.4$. As above,
\[
 V_G(x)<1.3^7\cdot1.7-\frac{0.8}{8\cdot8^2}(0.9\cdot 6)^7<-198 .
\]
The table gives the first negative orders $2k$ calculated by the two exact methods of Appendix~\ref{sec:checks}.
\begin{table}[htbp]
\centering
\begin{tabular}{lrrrr}
\toprule
Germ & $\mu$ & $w$ & Strong & Weak\\
\midrule
$G_{32,3}$ & $1\,787\,521$ & $937/248$ & 86 & 100\\
$G_{8,7}$ & $8\,004\,289$ & $6$ & 16 & 24\\
\bottomrule
\end{tabular}
\caption{First negative signed Bernoulli moments for the strong and weak parameters.}
\end{table}
In particular, the second germ satisfies
\[
 \Gamma^{\rm Ber}_{16}(G_{8,7};6)
 =-\frac{4937157688503410959952940427924687581}{129813920071665239424153681920}.
\]
The analytic proof of Theorem~\ref{thm:mom} is independent of these computations.

\newsect{The variance and the first negative index}\label{sec:scale}
Now take $G=G_{m,3}$, $m\ge5$. We give a quantitative result independent of the negative-value test. Let $K_S(m),K_W(m)$ denote the first indices $k$ with strictly negative coefficients for the strong and weak parameters, respectively, when these exist.
\begin{theorem}\label{thm:scale}
As $m\to\infty$, both $K_S(m)$ and $K_W(m)$ equal $\sqrt{7m}+O(1)$. For every sufficiently large integer $k$, taking $m=\lfloor k^2/8\rfloor$ gives counterexamples to both inequalities at order $2k$.
\end{theorem}
\hd{The spectral width and the first coefficient}
In \eqref{eq:spectrum} both the old and new first entries are nondecreasing in $\theta$. The first new entry at $\theta=3/q$ precedes the old one and the first Fermat entry. Thus
\[
 \beta_{\min}=3/q+(1-3/q)/(2m),\qquad
 w=4-\frac{7m-4}{mq},\qquad \mu=q^4+m(q-1)^3 .
\]
Set $\Delta(G)=w V_G(0)+3 V_G''(0)=\mu w-12\sum a_i^2$ and
$\mathcal G=\sum_\theta (1-3(1-2\rho)^2)$. In
$R P_B^\rho=B R(x/B)e^{\ii(1-2\rho)x/B}$ the linear coefficient is independent of $B$, and the quadratic coefficient is $(1-3(1-2\rho)^2)/(6B)$. Using the variance $(1-2/s)/12$ of the uniform list $j/s$, $1\le j<s$, in \eqref{eq:geometric} yields
\[
 \Delta(G)=q^4(w-4+8/m)+m(q-1)^3(w-4+6/q)-\mathcal G/(2m).
\]
By inclusion-exclusion, a sum of three nonzero residues mod $q$ occurs $q^2-3q+3$ times at each nonzero residue, and once fewer at zero. The sum of $1-3(1-2\rho)^2$ over all residues once each is $-2/q$. Consequently
\[
 \mathcal G=-2(q-1)(q-3)/q,\qquad
 \Delta(G)=(q-3)(2q^2-1)/m>0 .
\]
\hd{Splitting the generating function}
Set $x=\pi\sqrt z$. In coefficient expressions $[z^k]$, all even functions of $x$ are evaluated at this substitution. Define
\[
 C(z)=x\cot x,\qquad U_m(z)=m^{-2}\big(R(V_G-L_m^4)-mL_q^3\big).
\]
Then
\begin{equation}
 F_4=(R L_m)^4+m(R L_q)^3+m^2 R^3 U_m. \label{eq:split}
\end{equation}

\subsection{Uniform coefficient estimates}
\subsubsection*{The contribution from the pole at one}
By \eqref{eq:geometric}, $U_m$ is analytic and uniformly bounded on $|z|\le2$. In fact, with $B_2(u)=u^2-u+1/6$, the bracket in each summand after extracting the angular exponential is
\[
 R(P_{2m}^\rho-P_m^\rho)-m=x^2 B_2(\rho)/m+O(m^{-2}).
\]
This Taylor estimate is uniform on that disk and in $\rho$. Summing $O(m^3)$ terms and using the residue counts above gives
\[
 U_m(1)=-\frac{\pi^2}{m^3}\sum_\theta e^{2\pi\ii\theta} B_2(\rho)+O(m^{-1})
       =-\tfrac12+O(m^{-1}).
\]
\clearpage\noindent The Riemann sum in the preceding display has error $O(1/m)$ since the periodic function is Lipschitz. Two integrations by parts give $\int_0^1 e^{2\pi\ii u} B_2(u)\,du=1/(2\pi^2)$. Put $J_m=((1-z)R)^3 U_m$. Then $J_m(1)=-4+O(1/m)$, since $(1-z)R\to 2$. Cauchy's estimate shows that $(J_m-J_m(1))/(1-z)$ is uniformly bounded on $|z|\le3/2$. Thus
\[
 [z^k]m^2R^3 U_m=m^2\left[\big(-4+O(1/m)\big)\binom{k+2}{2}+O(k+1)\right].
\]
\subsubsection*{The two choices of exponent}
The identity $R L_m=x\cot(x/m)-C$ gives $R L_m=m-C+O(1/m)$, with an analytic error bounded uniformly on $|z|\le2$. Similarly $R L_q=m-1-C+O(1/m)$. The first two terms of \eqref{eq:split}, expanded in powers of $C$, have leading terms $2m^4-m^3(3+7C)$. The coefficient of the remainder is $O(m^2(k+1)+m(k+1)^2+(k+1)^3)$. Indeed each $C^j$, $j\ge1$, times a bounded analytic factor on this disk has coefficients $O((k+1)^{j-1})$ by removing its pole at one. Terms with $j\ge2$ have factors at most $O(m^{4-j})$. The remaining terms with $j\le1$ have factors $O(m^2)$.
\par
By the sine product, $[z^k]C=-2\zeta(2k)$ and $[z^k]\log R=\zeta(2k)/k$ for $k\ge1$. For any fixed $A>0$, uniformly for $1\le k\le A\sqrt m$, we obtain
\begin{equation}
 \begin{aligned}
 m^{-3}[z^k]F_4 &=14\zeta(2k)-2k^2/m+O_A(m^{-1/2}),\\
 m^{-3}[z^k]F_w &=14(1-1/k)\zeta(2k)-2k^2/m+O_A(m^{-1/2}).
 \end{aligned} \label{eq:asymptotic}
\end{equation}
For the second line, use the sum of absolute coefficients through order $\lfloor A\sqrt m\rfloor$ as a submultiplicative norm on truncated series. In this norm $\log R=O_A(\log m)$ and
$R^{w-4}=1-(7/m)\log R+O_A(m^{-2}\log^2 m)$.
The constant coefficient of $F_4$ is $2m^4+O(m^3)$, and each positive-order coefficient in range is $O_A(m^3)$. Convolution proves the second line, since $m^{-1}\log^2m=O(m^{-1/2})$.

\hd{Locating the first failure}
For $2\le k\le\sqrt m$ the main terms of \eqref{eq:asymptotic} are at least $5$. Both signs at $k=1$ follow from the strict variance inequality above and $4>w$. Take $A=4$. On $\sqrt m\le k\le4\sqrt m$ both normalized coefficients are
$14-2k^2/m+O(m^{-1/2})$. Outside a fixed sufficiently large distance from $\sqrt{7m}$, their signs in this interval are positive below the threshold and negative above it. This proves the first-index assertion. For $m=\lfloor k^2/8\rfloor$ the two normalized coefficients tend to $-2$.
\par
Thus every fixed finite set of orders eventually passes both tests along this family, even though every member with $m\ge32$ has a failure. Eventual positivity for a fixed germ and positive $\nu$ \cite[Theorem~1.4(f)]{BH} is consistent with this result. In these examples the failures occur at higher orders. For $G_{32,3}$ the strict variance inequality and the fourth-order strong inequality both hold.

\newsect{Simultaneous local variance and moment failures}\label{sec:joint}
For $f_{18}$ the exact variance and its unnormalized version are
\[
 \frac{V_2}{\mu}=\frac{2326969}{9307872}
       =\frac14+\frac1{9307872},\qquad
 V_2=\frac{2326969}{1824},\qquad
 12V_2-3\mu=\frac1{152}.
\]
These values also disprove the order-two instance of the strong Bernoulli-moment conjecture \cite[Conj.~1.3]{BH}. Its signed second Bernoulli moment is $\mu w/12-V_2$. The weaker bound at order two uses $d/12$ and is satisfied here.

\begin{cor}
Local variance counterexamples exist in every complex hypersurface dimension at least three. As the dimension varies, the spectral variance minus $w/12$ is unbounded above.
\end{cor}
\begin{proof}
The Thom–Sebastiani theorem gives a product of shifted spectra for sums in disjoint variables \cite[Rem.~2.5(a)]{BH}, \cite{MSS}. Both width and variance add. A square contributes a single shifted exponent $1/2$, hence width and variance zero. Adding squares to $f_{18}$ proves the dimension assertion. Summing $k$ independent copies of $f_{18}$ gives $\E=k/9307872$.
\end{proof}

The two discrepancies can also coexist in a single local spectrum. Write $m=16000$ and take the sum
\[
 S=f_{18}\oplus G_{m,3}
\]
in eight disjoint variables. Here $\oplus$ denotes addition of functions in separate variables. The origin is an isolated critical point of $S$.
\begin{cor}\label{cor:joint}
The germ $S$ violates Hertling's variance bound and the strong inequality at order two. Its weak inequality holds at order two and fails at a higher order. In fact, for every $\nu\in\mathbb R$ at least one signed Bernoulli moment of $S$ is strictly negative.
\end{cor}
\begin{proof}
Let $q=m-1$. Section~\ref{sec:scale} gives
\[
 0<-\E(G_{m,3})=\frac{(q-3)(2q^2-1)}{12m\,\mu(G_{m,3})}<\frac1{6q^2},
\]
since $\mu(G_{m,3})\ge q^4$. As $6q^2>9307872$, additivity yields $0<\E(S)<1/9307872$. Also $8-w(S)>1$, since $w(f_{18})=3$ and $w(G_{m,3})<4$. Thus $V_2(S)/\mu(S)<8/12$, proving both claims at order two by \eqref{eq:link}.

For $x_m=\pi-\pi/(4m)$, Section~\ref{sec:peak} gives $V_{G_{m,3}}(x_m)<0$. In \eqref{eq:finite} at $T^u=e^{2\pi\ii u}$, each $S_M$ is $-1$, and every $U_M^\rho$ is zero by the geometric sum. The centering factor is $e^{-4\pi\ii}=1$, so $V_{f_{18}}(\pi)=1$. Spectral symmetry gives $|2a_i|\le w$, hence $|V'_{f_{18}}(x)|\le5103\cdot3$. By $\pi<4$,
\[
 |V_{f_{18}}(x_m)-1|\le\frac{15309\pi}{4m}<1.
\]
The centered spectral sum is multiplicative by Thom–Sebastiani. Thus $V_S(x_m)<0$ and the criterion in Section~\ref{sec:sumtest} applies for every real $\nu$.
\end{proof}
\groupsection{IV \enspace / \enspace POSITIVE BERNOULLI MOMENTS}{Irreducible plane branches}\label{sec:positive}
In four variables the signed moments can fail. Plane branches exhibit the opposite behavior. In this part $\Gamma_{2k}$ abbreviates $\Gamma_{2k}^{\mathrm{Ber}}$ of \eqref{eq:ber}. For branches we start with the Puiseux pairs and use the actual width $w$. Thus $\alpha_j=\beta_j-1$ are centered at zero, and $V_{2k}=\sum_j\alpha_j^{2k}$. The spectral-genus estimate of Proposition~\ref{prop:genus} counts low exponents and addresses a different question.

\begin{theorem}\label{branch:thm:main}
Let \(g\ge1\) be the number of Puiseux pairs of a singular plane branch
\(f\). For every integer \(k\ge1\),
\[
 (-1)^k\Gamma_{2k}(f;w)\ge0.
\]
If \(g\ge2\) every inequality is strict. If \(g=1\) equality occurs
exactly at \(k=1\).
\end{theorem}

\subsection{The spectrum as a difference of rectangular sums}
Use Saito's incremental Puiseux notation \((k_i,n_i)\)
\cite[(1.4), (1.5.2) and (2.1)]{Saito}. Thus \(k_1>n_1\ge2\),
\(k_i>0\), \(n_i\ge2\) and \(\gcd(k_i,n_i)=1\). Set
\[
 b_1=k_1,\qquad b_{i+1}=n_i n_{i+1}b_i+k_{i+1},\qquad
 e_i=\prod_{j=i+1}^g n_j\quad(0\le i\le g).
\]
In particular \(e_g=1\), \(e_{i-1}=n_i e_i\), and
\(\gcd(n_i,b_i)=1\). Set \(\beta_j=\alpha_j+1\). For integers
\(a,b\ge1\) write
\[
 G_{a,b}(T)=\sum_{u=1}^{a-1}\sum_{v=1}^{b-1}T^{u/a+v/b}.
\]
For the \(i\)-th pair put \((a,b,c)=(n_i,b_i,e_i)\). Saito's formula
gives its exponents below one as the multiset
\begin{equation}\label{branch:eq:saito}
 \left\{\frac{u/a+v/b+r}{c}:
 u,v\in\mathbb Z_{>0},\ u/a+v/b<1,\quad r=0,\ldots,c-1\right\}.
\end{equation}
The remaining exponents are their reflections about one. Exponent one
does not occur for a plane branch \cite[\S4.3]{Saito}.

\begin{lemma}\label{branch:lem:rectangle}
The contribution of \eqref{branch:eq:saito} and its reflection is
\(G_{ac,bc}-G_{c,abc}\).
\end{lemma}
\begin{proof}
For \(1\le m\le abc\), write \(m=rab+s\) with \(1\le s\le ab\), and
let \(N(m)\) count positive integer solutions of \(bu+av=m\).
One has \(N(m+ab)=N(m)+1\): translation by \(a\) in the first
coordinate accounts for all solutions with that coordinate greater
than \(a\), and there is one other solution because \(b\) is invertible
modulo \(a\) and the resulting second coordinate is positive.
Hence \(N(m)=r+N(s)\). At exponent \(m/(abc)\) the coefficient of
\(G_{ac,bc}\) is \(N(m)\), since \(m\le abc\) forces the two upper
bounds on the coordinates. The second rectangle counts positive
solutions of \(abj+\ell=m\) with \(j<c,\ell<abc\). These correspond
to \(j=1,\ldots,r\). Subtracting gives \(N(s)\), exactly the
multiplicity in \eqref{branch:eq:saito}. If \(s=ab\) the multiplicity is zero
by coprimality. Both rectangles are symmetric about exponent one,
so the equality holds also above one.
\end{proof}

Put \(P=e_0\), \(Q=b_1e_1\), and for \(i<g\) put
\(A_i=n_i b_i e_i\), \(B_i=b_{i+1}e_{i+1}\). By regrouping the
preceding lemma,
\begin{equation}\label{branch:eq:decomp}
 \sum_j T^{\beta_j} =
 G_{P,Q}(T)+\sum_{i=1}^{g-1}\bigl(G_{e_i,B_i}(T)-G_{e_i,A_i}(T)\bigr),
 \qquad B_i-A_i=k_{i+1}e_{i+1}>0.
\end{equation}
The rectangular expression is consistent with the spectrum formula
in \cite[\S6]{BH}. The least exponent in the first pair is
\(s_0=P^{-1}+Q^{-1}<e_1^{-1}\). For \(i\ge2\) one has
\(b_i>n_{i-1}n_i b_{i-1}\) and the least exponent is
\(1/(n_i e_i)+1/(b_i e_i)>1/e_{i-1}\ge1/e_1\).
Consequently \(w=2-2s_0\).

\subsection{Coefficientwise positivity at the actual width}
Let \(R(x)=x/\sin x\) and
\[
 L_m(x)=\sum_{u=1}^{m-1}e^{2ix(u/m-1/2)}
       =\frac{\sin((1-1/m)x)}{\sin(x/m)}\quad(m\ge2),\qquad L_1=0.
\]
Putting \(t=2ix\) in \eqref{eq:ber}, a centered rectangle contributes a
product \(L_a L_b\). The signed moment is \((2k)!/4^k\) times the
coefficient of \(x^{2k}\). Euler's sine product \cite[(4.22.1)]{DLMF}
gives \(\log R(x)=\sum_{j\ge1}c_jx^{2j}\), with
\(c_j=\zeta(2j)/(j\pi^{2j})>0\).
For \(m\ge2\) put \(a=1-1/m\) and \(b=1/m\). Then
\begin{equation}\label{branch:eq:log}
 \log\frac{L_m(x)R(x)^v}{m-1}
   =\sum_{j\ge1}c_j(v-a^{2j}+b^{2j})x^{2j}.
\end{equation}
Indeed, the sine quotient divided by \(m-1=a/b\) is
\(R(bx)/R(ax)\). As \(a+b=1\),
\((a^l-b^l)-(a^{l+1}-b^{l+1})=ab(a^{l-1}-b^{l-1})\)
for \(l\ge1\). Thus \(a^{2j}-b^{2j}\le 1-2/m\).
If \(v\ge1-2/m\), exponentiating \eqref{branch:eq:log} gives
nonnegative even coefficients and positive constant term. At
equality the quadratic coefficient vanishes, and when \(m>2\)
all coefficients of even degree at least four are positive.

For \(B>A\) the identity \(L_m=\sin x\cot(x/m)-\cos x\) yields
\begin{align}
 R^w L_d(L_B-L_A)&=(L_dR^{w-1})D_{A,B}(x),\\
 D_{A,B}(x)&=x\bigl(\cot(x/B)-\cot(x/A)\bigr)\notag\\
 &=B-A+\sum_{j\ge1}2jc_j(A^{1-2j}-B^{1-2j})x^{2j}.\label{branch:eq:D}
\end{align}
All coefficients displayed in \eqref{branch:eq:D} are positive. For a
difference term in \eqref{branch:eq:decomp}, \(d=e_i\ge2\) and
\(s_0<1/e_1\le1/d\), so \(w-1>1-2/d\). The first factor therefore
has nonnegative coefficients and positive constant term. Each
difference term contributes strictly positively to every even degree.

The first rectangle factors as
\((L_PR^{1-2/P})(L_QR^{1-2/Q})\). By \eqref{branch:eq:log} it has
zero quadratic coefficient and positive even coefficients of
degree at least four, since \(Q>2\). This proves Theorem~\ref{branch:thm:main}.
Keeping only the constant term of \(L_{e_i}R^{w-1}\) in each
difference gives the explicit lower bound
\begin{equation}\label{branch:eq:bound}
 (-1)^k\Gamma_{2k}(f;w)\ge
 \frac{(2k)!}{4^k}\,2kc_k\sum_{i=1}^{g-1}(e_i-1)
                    (A_i^{1-2k}-B_i^{1-2k}) .
\end{equation}

\subsection{Fourth moment for two Puiseux pairs}
Write the pairs as \((q,p),(h,n)\) in the same convention. Then
\(P=pn\), \(Q=qn\), \(A=pqn\), \(B=A+h\). Put
\[
 H(u)=2u(1-u)(1-2u),\quad \delta=w-2+2/n>0,\qquad
 C=\frac{\delta^2}{48}+\frac{\delta+H(1/n)}{120}.
\]
Expanding \eqref{eq:ber} and extracting degree four from
\eqref{branch:eq:log}–\eqref{branch:eq:D} gives
\begin{align}
 \Gamma_4(f;w)
 &=V_4-\frac w2 V_2+\mu\left(\frac w{120}+\frac{w^2}{48}\right)\notag\\
 &=\frac{(P-1)(Q-1)}{120}\bigl(H(1/P)+H(1/Q)\bigr)\notag\\
 &\quad+(n-1)\left[
  (B-A)C+\frac\delta{12}(A^{-1}-B^{-1})
       +\frac{A^{-3}-B^{-3}}{30}\right].\label{branch:eq:four}
\end{align}
For the computation use \(c_1=1/6\), \(c_2=1/180\) and
\(H(u)=1-2u-(1-u)^4+u^4\). The quadratic and quartic coefficients
of \(L_nR^{w-1}/(n-1)\) are \(\delta/6\) and
\(\delta^2/72+(\delta+H(1/n))/180\), respectively. Multiplication
by \eqref{branch:eq:D} and conversion by \(4!/4^2=3/2\) gives
\eqref{branch:eq:four}. In particular
\(\Gamma_4(f;w)\ge(n-1)(A^{-3}-B^{-3})/30>0\).

For example, \((q,p)=(3,2)\) and \((h,n)=(1,2)\) have
\((P,Q,A,B)=(4,6,12,13)\). The exponents below one are
\(5/12,11/12\) and \((13+2j)/26\) for \(1\le j\le6\), with
the remaining exponents obtained by reflection. The resulting
values are \(\mu=16\), \(w=7/6\), \(V_2=721/468\),
\(V_4=3850357/11389248\) and \(\Gamma_4=2770229/56946240\).

\section{All reduced plane curves and sharp fourth moments}\label{sec:planeall}
Let $C$ be a reduced singular plane curve, $s=\beta_{\min}$ and $F_C(x;t)=R(x)^t\sum_j\exp(2\ii(\beta_j-1)x)$. We next allow several branches and arbitrary tangencies. The proof works at the actual width $w=2-2s$. The second-order case was proved in \cite{B}. We also compare different curves at the common parameter $2$.

\begin{theorem}\label{plane:main}
For every such \(C\), all coefficients of \(F_C(x;w)\) are nonnegative. At every even degree at least four they are strictly positive unless \(C\) is an ordinary node. Off the node,
\[
 \Gamma_4(C;w)= V_4-\frac w2V_2+\mu\!\left(\frac w{120}+\frac{w^2}{48}\right)
 \ge \frac1{405},
\]
with equality precisely for the ordinary cusp. For an irreducible branch with at least two Puiseux pairs the sharp lower bound is \(2770229/56946240\), with equality precisely at Puiseux characteristic \((4;6,7)\).
\end{theorem}
\begin{theorem}\label{plane:weak}
Let \(O_m\) be the ordinary \(m\)-fold point, where \(m=\operatorname{mult}C\ge2\). The difference \(F_C(x;2)-F_{O_m}(x;2)\) has nonnegative even coefficients. If \(C\) is not ordinary, every even coefficient of this difference, including its constant term, is positive. In particular,
\[
 \Gamma_4(C;2)\ge \frac{m-1}{15}(1-m^{-3})+\frac16(1-m^{-1})^2 .
\]
\end{theorem}

\subsection{Newton edges and coefficient increments}
Write \(z=(x/\pi)^2\) when taking coefficients of even series, and let
\[
 L_H(x)=\frac{\sin((1-1/H)x)}{\sin(x/H)},\qquad H\ge2.
\]
For \(u=1/H\), Euler's sine product gives
\begin{equation}\label{plane:elog}
 j[z^j]\log\bigl(R^tL_H/(H-1)\bigr)=\zeta(2j)\bigl[t-(1-u)^{2j}+u^{2j}\bigr].
\end{equation}
If \(a=1-u\) and \(b=u\), the sequence \(a^n-b^n\) is decreasing for \(n\ge1\), since consecutive differences are \(ab(a^{n-1}-b^{n-1})\). Thus the coefficients of \(R^tL_H\) are nonnegative for \(t\ge1-2u\), and its coefficients of degree at least four are positive for \(u<1/2\).

Suppose a convenient Newton polygon has a generic nondegenerate equation, with shifted spectral polynomial \(P(T)=\sum T^{\beta_j}\). If \(\nu\) is the minimum of its edge forms \(ui+vj\), and \(u_x,u_y\) are the reciprocals of the axis intercepts, the Newton spectrum formula \cite[Theorem 8]{AS} in dimension two gives
\begin{equation}\label{plane:faces}
\frac{P(T)}{(1-T)^2}=\sum_{i,j\ge0}T^{\nu(i,j)}
-\frac{(1-T^{u_x})^{-1}+(1-T^{u_y})^{-1}}{1-T}
+\frac1{(1-T)^2}.
\end{equation}
One first uses \(0<T<1\) in the lattice sums. This also defines the virtual series of an incomplete set of supporting lines, whose axis intercepts need not be integral. Multiply by \((2\ii x)^2R(x)^{t-2}\) and set \(T=e^{2\ii x}\). The left side becomes \(F_C(x;t)\) for the complete nondegenerate polygon. A single line of weights \((u,v)\) yields \(R^t L_{1/u}L_{1/v}\).

Add consecutive edges towards the first axis (exchange coordinates for the other direction). With common vertex \((p,q)\), \(q\ge1\), and old and new horizontal intercepts \(M<N\), the affected cone is \(i\ge pj/q\). The forms there are \(j/q+(i-pj/q)/b\), where \(b=M,N\). Summing over \(i\ge\lceil pj/q\rceil\) and then over \(j\) modulo \(q\) gives
\[
 (1-T)^{-1}(1-T^{1/b})^{-1}
 \sum_{\ell=0}^{q-1}T^{\ell/q+\res{-p\ell/q}/b}.
\]
The term \(\ell=0\) cancels the corresponding axis correction in \eqref{plane:faces}. Thus, with
\(\gamma_\ell=2\ell/q-1\), \(\sigma_\ell=2\res{-p\ell/q}-1\), and \(\kappa=t-1\), the increment is
\begin{equation}\label{plane:inc}
 \mathcal I=R^\kappa\sum_{\ell=1}^{q-1}e^{\ii\gamma_\ell x}
 \bigl[NR(x/N)e^{\ii\sigma_\ell x/N}-MR(x/M)e^{\ii\sigma_\ell x/M}\bigr].
\end{equation}
Pairing \(\ell\) and \(q-\ell\) makes the series real and even. For an integral residue the imaginary part of the bracket cancels before pairing. The increment is zero for \(q=1\) and has constant term \((q-1)(N-M)\) for \(q\ge2\).

\begin{lemma}\label{plane:edge}
Suppose \(q\ge2\), \(N>M>0\). If \(q\mid p\), assume \(\kappa\ge 1-2/q\). Otherwise put \(r=p\bmod q\) and assume \(M\ge q+r\) and \(\kappa\ge1-2/q+2/(qM)\). Then every even coefficient of \(\mathcal I\) is strictly positive.
\end{lemma}
\begin{proof}
In the divisible case \(\mathcal I=R^\kappa L_q x(\cot(x/N)-\cot(x/M))\). The cotangent difference has positive coefficients at every even degree, and \eqref{plane:elog} handles the first factor.

In the nondivisible case let \(a=1-1/q\), \(A=a^2\), and set \(1+E=\mathcal I/((N-M)R^\kappa L_q)\). Define
\[
 U_h(\sigma)=[x^h]R(x)e^{\ii\sigma x}
  =(2\ii)^h B_h((1+\sigma)/2)/h!,
 \qquad d_h=\frac{M^{1-h}-N^{1-h}}{N-M}.
\]
The linear term of each bracket vanishes, and its normalized coefficient at order \(h\ge2\) is \(-d_h U_h(\sigma_\ell)\), with \(0<d_h\le(h-1)M^{-h}\). The multiplication formula for Bernoulli polynomials gives
\(\sum_{\ell=1}^{q-1}U_2(\sigma_\ell)=(1-g^2/q)/3\), where \(g=\gcd(p,q)\). Consequently
\[
 \frac3{\pi^2}[z]\log(\mathcal I/\mathcal I(0))
 =\frac{\kappa-1+2/q}{2}
  -\frac{1-g^2/q}{(q-1)MN}>0 .
\]
Indeed the subtracted term is at most \(1/(qMN)\) and the assumed margin is at least \(1/(qM)\).

For the higher orders, the following simple majorant will be used: if \(|[z^j]E|\le B A^{j-1}\), then
\begin{equation}\label{plane:logmajor}
 j|[z^j]\log(1+E)|\le (A+B)^j-A^j .
\end{equation}
Expand the logarithm and majorize it by \(-\log(1-Bz/(1-Az))\).

If \(q=2\), then \(L_q=1\) and the two phases in the single summand vanish. Euler's expansion gives \(\pi^{2j}[x^{2j}]R(x)=2(1-2^{1-2j})\zeta(2j)<2\). Hence \(|[z^j]E|\le(2/M^2)(3/M^2)^{j-1}\). For \(j\ge2\) the right side of \eqref{plane:logmajor} is at most \(25/M^4<1/M\), since \(M\ge3\). The margin in \(\log R^\kappa\) is at least \(\kappa\ge1/M\).

For \(q\ge3\), the Bernoulli Fourier bound is \(\pi^h |U_h(\sigma)|\le 2\zeta(h)<10/3\) for \(h\ge2\), \(|\sigma|\le1\). Use
\[
 \frac{e^{\ii\gamma_\ell x}}{L_q(x)}
 =\frac{R(ax)}{q-1}\sinc(x/q)e^{\ii\gamma_\ell x}.
\]
The sinc factor is the average of \(e^{\ii xY/q}\) for \(Y\) uniform on \([-1,1]\), and \(|\gamma_\ell+Y/q|\le a\). Therefore the absolute coefficient at degree \(n\), multiplied by \(\pi^n\), is at most \((10/3)a^n/(q-1)\), also for \(n=0,1\). Convolution and the geometric derivative sum give
\begin{equation}\label{plane:Bdef}
 |[z^j]E|\le BA^{j-1},\qquad B=\frac{100}{9(M-1/a)^2}.
\end{equation}
For \(q\ge14\), \(B\le12/q^2\), \(A+B\le1-1/q-1/q^2\), and \((A+B)^2<1-2/q\). Comparing \eqref{plane:logmajor} with \eqref{plane:elog} for \(H=q\) gives strict positivity for all \(j\ge2\). Here \(\kappa-A^j>0\), so replacing \(\zeta(2j)\) by \(1\) in the lower bound is valid.

For \(3\le q\le13\), the certificate below treats the \(77\) pairs \((q,r)\). It yields \(j|[z^j]\log(1+E)|<\eta_q=(2/q)(1-1/q)(1-2/q)\) for \(j\ge2\). This is at most the main coefficient in \eqref{plane:elog}, using the monotonicity of \(a^{2j}-q^{-2j}\). The normalized series \(\mathcal I/\mathcal I(0)\) now has strictly positive logarithmic coefficients, and exponentiation proves the claim.
\end{proof}

\paragraph{Exact certificate and its infinite tail.}
Set \(M_0=q+r\) and calculate \(B\) in \eqref{plane:Bdef} at \(M_0\). For \(n\ge0\) put
\[
 b_{\ell n}=\frac{(2a)^n}{(n+1)!}
 \biggl[B_{n+1}\!\left(\frac{\ell}{q-1}\right)-
 B_{n+1}\!\left(\frac{\ell-1}{q-1}\right)\biggr],\qquad
 u_h(v)=2^h B_h(v)/h!.
\]
The formula for \(b_{\ell n}\) follows by integrating \(B_n\) over the corresponding sinc interval. It is \(\ii^{-n}[x^n](e^{\ii\gamma_\ell x}/L_q(x))\).
Let \(\lceil y\rceil_8=10^{-8}\lceil10^8y\rceil\), and for \(j\le20\) define
\[
 \begin{gathered}H_j=\left\lceil 10^j\sum_{h=2}^{2j}\frac{h-1}{M_0^h}
  \left|\sum_{\ell=1}^{q-1}b_{\ell,2j-h}\,u_h(\res{-r\ell/q})\right|\right\rceil_8,\\
 D_j=\left\lceil jH_j+\sum_{i=1}^{j-1}H_iD_{j-i}\right\rceil_8 .\end{gathered}
\]
Here \(H_j\) majorizes \(|[z^j]E|\) by \(\pi^2<10\) and the bound on \(d_h\). The exact calculation verifies the following maxima within each \(q\), with entries rounded upward after multiplication by \(1000\):
\[
\begin{array}{c|rrrrrrrrrrr}
q&3&4&5&6&7&8&9&10&11&12&13\\\hline
\sum_{j\ge1}H_j&183&149&129&115&105&98&93&89&86&84&83\\
\max_{j\le20}D_j/\eta_q&897&547&417&353&317&298&284&274&267&262&258\\
21BA^{20}/\eta_q&1&1&8&26&60&111&174&245&321&398&474
\end{array}
\]
For \(j>20\) set \(H_j=BA^{j-1}\) and use the same recurrence for \(D_j\) without rounding. The series \(zH'(z)/(1-H(z))\) majorizes the logarithmic derivative. Since \(jA^{j-1}\) decreases for \(j\ge21\), the recurrence gives \(D_j/\eta_q\le1/2+\sum_{i\ge1}H_i<1\) by induction. This checks infinitely many orders. The computation is confined to a finite prefix of a majorant. The accompanying \texttt{verify\_edges.py} also compares the Bernoulli recurrence with direct formal-series division.

\subsection{Actual width during spectral recombination}
Choose initially the supporting edge through the meeting point \((r_*,r_*)\) of the diagonal and the convenient Newton boundary. An endpoint lies on each side of the diagonal (one can be on it). As all endpoint degrees are at least \(m\ge3\), both weights \(u,v\) are at most \(1/2\), and \(u+v=1/r_*\le2/m\). For any supporting face with primitive normal \((A_0,B_0)\) and weighted degree \(D\), the discrepancy bound gives
\begin{equation}\label{plane:lct}
 s=\operatorname{lct}_0(C)\le(A_0+B_0)/D .
\end{equation}
Here the least shifted spectral number agrees with the minimal exponent, and its minimum with \(1\) is the log canonical threshold \cite{MP}. Also \(s\le1\) by spectral symmetry. Thus \(w\ge2-2(u+v)\) for the initial edge. Its contribution is nonnegative by \eqref{plane:elog}, splitting the exponent into \(1-2u\) and \(1-2v\) plus a nonnegative remainder.

Move along edges to each axis. Toward the first axis \(p\ge q\ge1\), and the old edge gives \(s\le1/q-(p-q)/(qM)\). When \(q\nmid p\), this implies \(1/q-s\ge1/(qM)\) and \(M>p\ge q+(p\bmod q)\). When \(q\mid p\), \(s\le1/q\) suffices. Consequently every generic-boundary increment is nonnegative at the \emph{original} exponent \(w\).

For possible degeneracy, take normalized coordinates as in \cite[Definition 3.5 and Proposition 3.6]{Paemurru}, and make the polygon convenient by adding sufficiently high pure powers if necessary. Finite right determinacy preserves the singularity. An added edge has lattice length one, because a missing pure axis at the start means a coordinate axis is a component and the curve is reduced. For an original face of primitive normal \((A_0,B_0)\), write the face as a monomial times \(\prod_{\xi\ne0}(y^{A_0}-\xi x^{B_0})^{b_\xi}\). For every repeated factor of multiplicity \(b\ge2\), normalization gives
\begin{equation}\label{plane:inv}
 D\ge(A_0+B_0+1)b,\qquad D\ge3b,\qquad 1/b-s\ge1/D .
\end{equation}
Indeed the degree is \(A_0i_0+B_0j_0+A_0B_0\sum b_\xi\). For \((1,1)\) normalization gives \(i_0,j_0\ge b\). For \(A_0=1,\ B_0\ge2\) it gives \(j_0\ge b\), with a symmetric argument if \(B_0=1\). Otherwise \(A_0B_0\ge A_0+B_0+1\) by coprimality. The last inequality in \eqref{plane:inv} follows from \eqref{plane:lct}.

Apply a smooth toric refinement including the first blowup ray. A repeated face factor yields a point \(P\) on one exceptional component \(E\), away from component intersections. In coordinates \(E=\{u=0\}\), write its strict transform as \(v^b+\sum_{j=1}^b c_j(u)v^{b-j}=0\), \(c_j(0)=0\), and take \(v=0\) not to be a component. After blowing down by \(X=u,\ Y=uv\), define an auxiliary curve
\[
 C_P:\quad
 \left(Y^b+\sum_{j=1}^b X^jc_j(X)Y^{b-j}\right)
 \prod_{\nu=1}^{D-b}(Y-t_\nu X)=0
\]
with distinct nonzero \(t_\nu\). It has multiplicity \(D=\operatorname{ord}_E C\), and on its first exceptional component recreates the given transform at \(P\). Every added line is transverse and in a distinct direction. In centered spectral notation,
\begin{equation}\label{plane:recombine}
 \Sp(C)-\Sp(C_{\mathrm{gen}})=\sum_P\bigl(\Sp(C_P)-\Sp(O_{D(P)})\bigr).
\end{equation}
For completeness, in the local resolution-tree formula \cite[Lemma 3.1]{Kerner}, a vertex with multiplicity \(D_i\), \(a_i\) arrowheads and children \(j\) contributes to the coefficients at \(\pm x,\ x=\ell/D_i,\ 0\le\ell<D_i\) by
\[
 -1+a_i(1-x)+\sum_{j\text{ child}}\res{-xD_j}
       +\mathbf1_{i\ne\mathrm{root}}\bigl(1-\res{xD_{\mathrm{parent}}}\bigr).
\]
The zero exponent is counted once. Replacing \(b\) generic arrows by the strict-transform subtree changes this formula only through the arrow and child terms at the attachment and the terms inside the attached subtree. Those changes agree for the auxiliary curve because the attaching multiplicity and all later blowups are identical. Comparing all attachment points proves \eqref{plane:recombine}.

Multiply every difference in \eqref{plane:recombine} by the same \(R^w\) after spectral evaluation. The initial auxiliary edge lies on \(i+j=D\), from \((0,D)\) to \((D-b,b)\). Its contribution cancels the ordinary \(D\)-fold point. Every remaining step has \(q\le b,\ p\ge D-b\ge2b,\ M\ge D\). Hence \(1/q-s\ge1/D\ge1/(qM)\). Lemma~\ref{plane:edge} applies. A new repeated root \(b'\) satisfies \(b'\le b\) by the vertical length bound, and its new weighted degree \(D'\ge D\) because all auxiliary monomials have total degree at least \(D\). Thus \(D'\ge3b'\) and \(1/b'-s\ge1/D'\), preserving the two needed parts of \eqref{plane:inv}.

This recursion terminates. At each unresolved point count the least number of remaining point blowups to make the reduced total transform simple normal crossings. The local toric refinement for \(C_P\) can include the rays \((1,1),(1,2)\). After the first blowup, the next ray blows up \(P\) itself, a necessary step. Blowups at distinct points commute, and further blowups of normal-crossing points preserve the crossing property. The sum of the remaining counts for the resulting unresolved subproblems is therefore strictly smaller. This proves nonnegativity for \(m\ge3\), and a center weight strictly below \(1/2\) gives strict positivity from degree four onwards. For \(m=2\), the splitting lemma reduces \(C\) to \(x^2+y^n,\ n\ge2\), and the generating function is \(R^{1-2/n}L_n\). This is constant for \(n=2\), and otherwise \eqref{plane:elog} gives strict signs at the asserted orders.

\subsection{Sharp values and the weak minimization}
Let \(h(u)=1-2u-(1-u)^4+u^4=2u(1-u)(1-2u)\). The initial edge contribution and \eqref{plane:elog} imply
\begin{equation}\label{plane:centre4}
 \Gamma_4(C;w)\ge
 \frac{(1/u-1)(1/v-1)}{120}\,[h(u)+h(v)] .
\end{equation}
For \(m\ge3\), order \(u\le v\). Then \(u\le1/3,\ v\le1/2\), and retaining \(h(u)\) alone gives \(120\Gamma_4\ge 8/27\). Equality in this bound would require \(u=1/3,\ v=1/2\), contradicting \(u+v\le2/3\). For \(m=2\) use \(u=1/n,\ v=1/2\). The same lower bound is strict for \(n>3\). The cusp's centered spectrum \(\{-1/6,1/6\}\) gives equality at \(1/405\).

For a branch with at least two Puiseux pairs, use the incremental pairs of \cite{Saito}. If \(e=\prod_{i\ge2}n_i\), then \(P=n_1e\ge4,\ Q=k_1e\ge6\), where \(k_1>n_1\ge2\). In Puiseux coordinates the unique original compact face joins \((Q,0)\) to \((0,P)\), with primitive weights both exceeding one. Its face polynomial is \((y^{n_1}-c'x^{k_1})^e\), so the previous argument and \eqref{plane:centre4} apply. The right side of \eqref{plane:centre4} with \(u=1/P,\ v=1/Q\) grows with \(P,Q\), because both \(1/u-1\) and \((1/u-1)h(u)=2(1-u)^2(1-2u)\) decrease with \(u\). If \(Q\ge7\), the bound at \((4,7)\) is \(5967/109760>2770229/56946240\). If \(Q=6\), necessarily \((n_1,k_1,e)=(2,3,2)\), and the characteristic is \((4;6,6+b)\) with positive odd \(b\). Saito's spectrum formula gives \(w=7/6\). The first group is \(\{\pm7/12,\pm1/12\}\) and the second consists of \(j/K-1/2\), \(1\le j<K\), for \(K=12+b\). Therefore the difference of the two generating functions at \(K\) and \(13\) is
\[
 R^{7/6}(L_K-L_{13})=R^{1/6}x(\cot(x/K)-\cot(x/13)),
\]
strictly positive coefficientwise for \(K>13\). At \(K=13\), the lower half of the shifted spectrum is \(5/12,\,11/12,\,1/2+j/13\ (1\le j\le6)\). Substitution gives \(\mu=16,\ V_2=721/468,\ V_4=3850357/11389248\) and the claimed fourth moment. This also provides the sharp answer for exactly two pairs.

For Theorem~\ref{plane:weak}, start instead with the line \(i+j=m\), including it as a virtual supporting line if it meets the polygon at just one vertex. Extend in each direction with the successive true lines. From slope \(-1\) towards the first axis, the old slope has magnitude at most \(1\), so \(M\ge p+q\). Thus the hypotheses of Lemma~\ref{plane:edge} hold for \(t=2\), even when \(p<q\). Recombine by \eqref{plane:recombine}. The auxiliary curves again start at \(i+j=D\), so the same argument and termination apply. This expresses \(F_C(x;2)-F_{O_m}(x;2)\) as a finite sum of increments, each either zero or positive at every even degree. Its constant term is \(\mu-(m-1)^2\), positive for a nonordinary point by the plane-curve Milnor number formula
\[
 \mu-(m-1)^2=(m-b_0)+\sum_{Q\ne0}m_Q(m_Q-1)
\]
where \(b_0\) is the number of branches and \(m_Q\) are strict-transform multiplicities at infinitely near points. Indeed a singular branch forces \(m>b_0\), and a tangency of smooth branches forces some \(m_Q\ge2\). Finally \(F_{O_m}(x;2)=(x\cot(x/m)-x\cot x)^2\). Taking its fourth coefficient proves the displayed bound.

\newsect{Positive moments for a pure-power sum with one mixed monomial}\label{sec:mixedall}
The seven-term counterexample and the family $H_{m,d}$ both use several mixed monomials. We now determine signs for sparse polynomials with precisely one such term. Here and henceforth $R=x/\sin x$. The common fourth-order normalization is
\[
 \Gamma_4(f;v)=V_4-\tfrac v2 V_2+\mu(v/120+v^2/48).
\]
\begin{theorem}\label{mixed:thm:main}
Let \(d\ge2\), \(a_i\ge2\), \(n_i\ge1\) be integers, and let
\(f(x)=\sum_i x_i^{a_i}+\lambda\prod_i x_i^{n_i}\), where
\(\lambda\in\mathbb C^\times\). Write
\[
 u_i=\frac1{a_i},\quad U=\sum_i u_i,\quad
 S=\sum_i n_i u_i,\quad D=\prod_i a_i,\quad
 m=\min_i n_i,\quad B=\max_i n_i.
\]
Assume the critical point in question is isolated. Then
\((-1)^k\Gamma_{2k}(f;d)>0\) for every \(k\ge0\).
If \(S<1\), then \(w=d-2s\) with \(s=U+(1-S)/B\). In that regime the following bounds hold.
\begin{enumerate}
\item If \(m\ge2\), then \(-\Gamma_2(f;w)>0\) and
\(\Gamma_4(f;w)>0\).
\item If \(m\ge3\), then every positive even order has strict sign, with
\[
 \Gamma_4(f;w)\ge\frac{DU}{60}(1-1/m)^2(1-2/m),\qquad
 (-1)^k\Gamma_{2k}(f;w)\ge
    \frac{(2k)!\,DU}{16(4\pi^2)^k}\frac{(1-2s)_k}{k!}
 \quad(k\ge3).
\]
\end{enumerate}
Here \((b)_k\) denotes the rising factorial.
\end{theorem}
Item~1 leaves the higher strong signs undecided for some exponent vectors containing a two.
Br\'elivet–Hertling had already proved the strong form in the quasihomogeneous
case and for the three-variable hyperbolic family \(T_{pqr}\)
\cite[Theorem~1.4]{BH}. Our certificates below do not test a finite list of
singularities. They cover a continuous compact parameter domain, and a
separate analytic tail estimate controls all remaining orders.
\subsection{Spectrum and a one-dimensional integral}
If \(S>1\), the Newton spectrum is unchanged from the pure-power sum. If
\(S=1\) and the point is isolated, \(f\) is weighted homogeneous. In these
cases the known strong inequalities imply the strict weak ones by
multiplication by \(R(x)^{d-w}\), where \(R(x)=x/\sin x\). This factor has
strictly positive even coefficients since \(d-w>0\), and the constant
term of the strong series is \(\mu>0\). Thus we may assume \(S<1\),
and put \(\delta=1-S\), \(h_0=\prod_i(1-u_i)\).
For each \(i\), the compact facet omitting the \(i\)-th coordinate vertex
contains the mixed vertex and all other coordinate vertices. Its vertices
are linearly independent, so its face polynomial has no critical point
in the algebraic torus. The Newton boundary is convenient. This also
ensures isolation and shows that the computation is independent of the
choice of nonzero \(\lambda\).

Let \(\nu(z)=\sum_i u_i z_i+\delta\min_i(z_i/n_i)\) on the nonnegative
orthant, and \(Q_u(q)=(1-q)/(1-q^u)\).
Steenbrink's face formula, in the normalization of
\cite[Theorem~8]{AS}, gives
\begin{equation}\label{mixed:eq:cone}
 P(q)=\sum_j q^{\beta_j}=(1-q)^d\sum_{z\in\mathbb Z_{\ge0}^d}
 q^{\nu(z)}+
 \sum_{I\subsetneq[d]}(-1)^{d-|I|}\prod_{i\in I}Q_{u_i}(q).
\end{equation}
Indeed, faces containing the mixed vertex give the inclusion–exclusion
sum for the union of the maximal cones. Every such face has
\(k(\sigma)=d\) in the cited formula. A remaining face indexed by \(I\)
lies in, and spans, its \(|I|\)-dimensional coordinate subspace. Its
linear weight is \(\sum_{i\in I}u_i z_i\), giving its term in
\eqref{mixed:eq:cone}. The origin is counted as the empty coordinate face.
Separating lattice points with at least one zero coordinate, where the
two weights coincide, also gives
\[
 P(q)=(1-q)^d\sum_{z_i\ge1}q^{\nu(z)}+
 q^U\,\frac{\prod_i(1-q^{1-u_i})-(1-q)^d}{\prod_i(1-q^{u_i})}.
\]
The lowest exponent of the first term is \(\nu(1,\ldots,1)=s\). The
second starts at exponent at least \(U+1-\max_i u_i>s\), since
\(\delta/B\le1-U<1-\max_i u_i\). This proves the assertion about \(w\)
using spectrum symmetry.

Subtract the pure-power contribution in \eqref{mixed:eq:cone}. For \(0<q<1\),
use \(q^{\delta h}-1=\delta\log(q)\int_0^h q^{\delta t}\,dt\), where
\(h=\min_i(z_i/n_i)\). At fixed \(t\), the summation in each coordinate
starts at \(\lceil n_it\rceil\). Translating \(t\) by one multiplies the
integrand by \(q^{S+\delta}=q\), so summing the periods gives
\begin{equation}\label{mixed:eq:qint}
 P(q)=\prod_i(Q_{u_i}(q)-1)+
 \frac{\delta\log q}{1-q}\prod_i Q_{u_i}(q)
 \int_0^1 q^{\,t+\sum_i u_i(\lceil n_it\rceil-n_it)}\,dt .
\end{equation}
We may continue in \(\log q\) near zero. For a uniform \(t\in[0,1]\), set
\[
 Y_n=2\{nt\}-1,\qquad Y=Y_1,\qquad Z=\sum_i u_iY_{n_i},\qquad H=Y-Z .
\]
Then \(H(1-t)=-H(t)\) almost everywhere. With
\(\mathcal L_u(x)=L_{1/u}(x)=\sin((1-u)x)/\sin(ux)\), substitution of \(q=e^{2ix}\) in
\eqref{mixed:eq:qint} yields
\begin{equation}\label{mixed:eq:spectral}
 V(x):=e^{-idx}P(e^{2ix})=
 \prod_i \mathcal L_{u_i}(x)-\delta D R(x)^{1-d}
            \prod_iR(u_i x)\,\mathbb E\cos(xH),\qquad
 \mu=D(h_0-\delta).
\end{equation}
For any \(v\), the coefficient of \(x^{2k}\) in \(R(x)^v V(x)\)
is \(4^k(-1)^k\Gamma_{2k}(f;v)/(2k)!\).
\subsection{Analytic weak inequalities}\label{mixed:sec:weak}
Put \(A_b(x)=\sin(bx)/\sin x\) for \(0<b\le1\). Multiplying
\eqref{mixed:eq:spectral} by \(R(x)^d\) gives \(D\prod_i R(u_ix)\)
times the bracket
\[
 W(x)=\prod_i A_{1-u_i}(x)-\delta R(x)\mathbb E\cos(xH).
\]
The series \(A_b/b\) is coefficientwise nonnegative by the Euler product
\(\log(A_b/b)=\sum_{k\ge1}\zeta(2k)(1-b^{2k})x^{2k}/(k\pi^{2k})\).
For \(|y|\le1\) and \(k\ge1\), the classical absolutely convergent
Fourier series for Bernoulli polynomials \cite[\S24.8]{DLMF} gives
\[
 [x^{2k}]R(x)\cos(yx)
 =-\frac2{\pi^{2k}}\sum_{j\ge1}\frac{\cos(\pi j(1-y))}{j^{2k}}
 \ge-\eta_k,\qquad \eta_k=\frac{2\zeta(2k)}{\pi^{2k}}.
\]
Since \(A_{1-u}=R(x)\int_0^{1-u}\cos(yx)\,dy\) and the same integral to
\(1\) gives \(1\), for \(u\le1/2\) and \(k\ge2\),
\[
 \frac{[x^{2k}]A_{1-u}}{\eta_k u}
 =\frac1{\zeta(2k)}\sum_{j\ge1}\frac{\sin(\pi j u)}{\pi j u}\,j^{-2k}
 \ge\frac{2/\pi-(\zeta(4)-1)}{\zeta(4)}>\frac{51}{100}.
\]
Here the last inequality follows from \(\pi<22/7\) and
\(\zeta(4)<13/12\). The product contributes at least
\(\eta_k U(1-U)51/100\), by retaining one positive-order factor at a time
and using \(\prod_i(1-u_i)\ge1-U\).

For \(n\ge1\), \(Y=W_n+Y_n/n\), with
\(W_n=(2\lfloor nt\rfloor+1-n)/n\) independent of the uniform coordinate
\(Y_n\) on \([-1,1]\). If \(C(x)=1-x\cot x\), differentiation of
\(\sinc(x/n)\) gives
\begin{equation}\label{mixed:eq:linear}
 R(x)x\,\mathbb E[Y_n\sin(xY)]=n C(x/n).
\end{equation}
Also \(H(t)=-1+U+2\delta t+2\sum_i u_i\lfloor n_it\rfloor\) almost
everywhere. It is monotone with endpoint limits \(\pm(1-U)\), so
\(|Y-\theta Z|\le1\) for \(0\le\theta\le1\). By the triangle inequality in
\(L^2\), \(\mathbb E Z^2\le U^2/3\). Taylor expansion with integral remainder
in \(Z\), followed by the lower coefficient bound for
\(R(x)\cos(x(Y-\theta Z))\), gives
\[
 [x^{2k}]R(x)\mathbb E\cos(xH)
 \le\eta_k\sum_i u_i n_i^{1-2k}+\frac{\eta_{k-1}U^2}{6}
 \qquad(k\ge2).
\]
If all \(n_i\ge2\), this is at most \(\eta_k(U/8+5U^2/2)\), because
\(\eta_{k-1}/\eta_k\le15\). Since \(\delta\le1-2U\), the \(2k\)-th
coefficient of \(W\), normalized by \(\eta_k U\), is bounded below by
\[
 \tfrac{51}{100}(1-U)-(1-2U)(\tfrac18+\tfrac52 U)
 =5U^2-\tfrac{69}{25}U+\tfrac{77}{200}
 \ge \tfrac{103}{25000}.
\]
For \(k=1\) the remainder has nonpositive coefficient (the kernel
has constant coefficient \(1\)), and the correction is bounded above by
\(\eta_1 U/2\) before multiplication by \(\delta\).
The direct second-order coefficient
\([x^2]A_{1-u}=\eta_1 u(1-u)(1-u/2)\) gives the positive normalized
lower bound \((1-U)(1-U/2)-(1-2U)/2\).
The constant term is at least \(S-U>0\).
This argument, including the one-variable case, is valid for arbitrary
positive real \(u_i\) with \(\sum_i n_iu_i<1\).

If some \(n_i=1\), put \(b=1-\sum_{n_i=1}u_i\).
The identity \(A_{1-u}A_{1-v}-A_{1-u-v}=A_u A_v\) shows that the factors
with \(n_i=1\) dominate \(A_b\) coefficientwise. For each remaining
coordinate,
\(
 A_{1-u}(x)-A_{1-u/b}(bx)=A_{u/b}(bx)A_{1-b}(x)
\)
has nonnegative coefficients, and its new weight \(u/b\) is less than
\(1/2\). The remaining weights \(u_i/b\) satisfy the previous hypotheses. In their notation \(H=b\widetilde H\) and
\(\delta R(x)=A_b(x)\widetilde\delta R(bx)\).
Thus \(W\) dominates \(A_b(x)\widetilde W(bx)\), whose even coefficients
are all strictly positive. If all \(n_i=1\), the bracket is
\(\prod_i A_{1-u_i}-A_{1-U}\). Combining two factors produces the strictly
positive-coefficient product \(A_u A_v\). Further combinations multiply
such terms by factors with positive constant terms and add nonnegative
series. Since \(d\ge2\), every even coefficient is strict.
\subsection{Preparation for the strong estimates}
Let \(e=2s\), \(\kappa=1-e\), \(z=(x/\pi)^2\) and
\(r(z)=R(\pi\sqrt z)\). Let \(V^0\) be the centered spectral expression
\eqref{mixed:eq:spectral} for the same pure powers with all mixed exponents
set to one. Subtracting the two spectral expressions gives
\begin{align}
 R(x)^wV(x)&=R(x)^wV^0(x)+D P_*(z)F(z),\label{mixed:eq:decomp}\\
 P_*(z)&=\prod_i r(u_i^2z),\qquad
 F(z)=r(z)^\kappa\left(\frac{\sin((1-U)x)}x-\delta\mathbb E\cos(xH)\right).
\end{align}
The baseline term is coefficientwise nonnegative. To see this, let
\(c_j=\zeta(2j)/(j\pi^{2j})\).
If positive \(v_i\) sum to \(1\), the logarithm of
\(R^{d-2}\prod_i\mathcal L_{v_i}\), normalized to have constant term \(1\),
has \(x^{2j}\) coefficient \(c_j\sum_i q_j(v_i)\), where
\(q_j(v)=1-2v+v^{2j}-(1-v)^{2j}\). This polynomial is concave on
\([0,\frac12]\), vanishes at the endpoints, and satisfies
\(q_j(1-v)=-q_j(v)\). If a single \(v_*>1/2\), then each other summand
is at least \(v_iq_j(1-v_*)/(1-v_*)\). Their sum cancels the possible
negative contribution. This proves the coefficient claim in the
unit-sum case. For the general baseline, write
\(a=u_d,\ b=1-\sum_{i<d}u_i\), and use \(a<b\).
Writing \(V_j^0\) for the baseline on the first \(j\) variables,
\eqref{mixed:eq:spectral} gives the identity
\[
 R^{d-2}V_d^0
 =R^{d-2}\mathcal L_b\prod_{i<d}\mathcal L_{u_i}
   +x(\cot(ax)-\cot(bx))\,R^{d-3}V_{d-1}^0.
\]
It follows by substituting
\(V_j^0=\prod_{i\le j}\mathcal L_{u_i}
 -A_{1-\sum_{i\le j}u_i}\prod_{i\le j}(\sin x/\sin(u_ix))\).
The cotangent difference multiplied by \(x\) has positive constant term
and positive even coefficients, by the Euler product for \(R\). Now
\(V_1^0=0\). Induction gives the desired result since
\(w-(d-2)=2(1-s)>0\).

The sawtooth Fourier series also gives
\(\mathbb E Y_{n_i}Y_{n_j}=c_{ij}/3\) and
\(\mathbb E YY_{n_i}=1/(3n_i)\), where \(c_{ij}=\gcd(n_i,n_j)^2/(n_in_j)\).
Comparison of the second-order coefficients of \eqref{mixed:eq:spectral}
yields
\begin{equation}\label{mixed:eq:second}
 -\Gamma_2(f;w)=\frac{\delta D}{6}
 \left(\sum_i u_i(1-1/n_i)+\sum_{i<j}c_{ij}u_i u_j
          -\frac{h_0-\delta}{B}\right).
\end{equation}
By \(1-h_0\ge U-\sum_{i<j}u_i u_j\), the parenthesis multiplied by \(B\)
is at least
\[
 \sum_i \ell_i u_i+\sum_{i<j}(Bc_{ij}-1)u_iu_j,\qquad
 \ell_i=(n_i-1)(B-n_i)/n_i .
\]
A negative coefficient \(Bc_{ij}-1\) has an endpoint with
\(1<n_i<B\). Charge its absolute contribution to one such endpoint.
For that endpoint \(1-Bc_{ij}\le 1-1/n_i\le\ell_i\). The sum of
charges to \(i\) is less than \(\ell_i u_i\), since
\(\sum_{j\ne i}u_j<1\). If all \(n_i=B\ge2\), all pair coefficients
are \(B-1>0\). If some are interior, at least one positive linear
term survives the charges. This proves strictness for \(m\ge2\).
\subsection{The fourth moment}
Write \(p=\delta/B\), \(R_j=\sum_i u_i^j\), \(A_j=\sum_i u_i/n_i^j\)
and \(C=3\mathbb E Z^2\ge R_2\). Then
\(3\mathbb E H^2=1-2A_1+C\). Convexity of the fourth power and the independent
decomposition in \eqref{mixed:eq:linear} give
\begin{equation}\label{mixed:eq:fourthconvex}
 15\mathbb E H^4\le 3-20A_1+8A_3+10U^2+8UA_2-12U^2 A_1+3U^4.
\end{equation}
Indeed, \(H=\sum_i(u_i/U)(Y-UY_{n_i})\). For each \(i\), writing
\(n=n_i\), the three mixed moments
\(\mathbb E Y^3Y_n,\ \mathbb E Y^2Y_n^2,\ \mathbb E YY_n^3\) are respectively
\(1/(3n)-2/(15n^3),\ 1/9+4/(45n^2),\ 1/(5n)\), by integrating
the independent summands. Expanding the fourth power proves
\eqref{mixed:eq:fourthconvex}. Expanding \eqref{mixed:eq:spectral} at order four gives
\begin{align*}
 \frac{240\Gamma_4}{D}
 &=h_0\bigl(4(U-3R_2+2R_3)-4p+20p^2\bigr)\\
 &\quad-\delta\bigl(2(\kappa+R_4)+5(\kappa+R_2)^2
                     -30(\kappa+R_2)\mathbb E H^2+15\mathbb E H^4\bigr).
\end{align*}
Let \(t=U/S,\ \rho=R_2/U^2,\ \ell=1/(Bt),\ c=1/m,\ v=A_1/U\).
Then \(0<\rho<1,\ 0<\ell\le1,\ t\le v\le c\le1/2\). The lower bound
for \(v\) is Jensen's inequality. Also \(U=St,\ p=\delta t\ell\),
and \(s=U+p\le 1/2\), by \(s=t(S+\delta\ell)\). Define
\[
 G=40p+(30-10\rho)U+(1-\rho)(5\rho+3)U^3
       +v\bigl(-40s+(20\rho-12)U^2+8c^2+8Uc\bigr).
\]
From \(R_4\le U^2R_2,\ R_3\ge R_2^2/U,\ A_2\le cA_1,\
A_3\le c^2A_1\), and the moment bounds, the second parenthesis is at
most \(20p^2-4p+U(G-4)\). Finally
\[
 1-U\le h_0\le 1-U+\tfrac12 U^2(1-\rho).
\]
Since \(20p^2-4p\ge-4p\), and
\(1-3\rho U+2\rho^2 U^2=(1-\rho U)(1-2\rho U)\ge0\), we obtain
\begin{align}
 \frac{240\Gamma_4}{DU}\ge J:={}&
 4(1-U)(1-3\rho U+2\rho^2U^2)-2pU(1-\rho) \notag\\
 &+(1-t)(-4\delta\ell+20t\delta^2\ell^2)+4\delta-\delta G .
 \label{mixed:eq:J}
\end{align}
The bound is affine in \(v\), so the endpoints \(v=t,c\) suffice.
For \(m\ge3\), put \(c=C_0/3,\ t=cT\), and certify
\(J-4(1-c)^2(1-2c)\) on \((S,T,\ell,\rho,C_0)\in[0,1]^5\).
For \(m=2,\ B\ge3\), put \(c=1/2\). When \(t\le1/3\) use \(t=T/3\)
and certify \(J\). When \(t\ge1/3\) use \(t=(2+T)/6\), \(1/B=L/3\),
and certify \(tJ\). In the last case \(p=\delta L/3\), so multiplying
the second line of \eqref{mixed:eq:J} by \(t\) removes \(1/t\).
Here are the exact tensor Bernstein data below.
\begin{center}
\begin{tabular}{lllll}\toprule
Case & Multidegree & Positive & Zero & Least positive\\\midrule
\(m\ge3\), each endpoint & \((4,3,2,2,3)\) & 609 & 111 & \(1/36\)\\
\(m=2,\ t\le1/3,\ v=t\)&\((4,3,2,2)\)&180&0&\(2/9\)\\
\(m=2,\ t\le1/3,\ v=c\)&\((4,3,2,2)\)&180&0&\(16/27\)\\
\(m=2,\ t\ge1/3\), each endpoint&\((4,4,2,2)\)&222&3&\(1/24\)\\
\bottomrule\end{tabular}
\end{center}
These data are reproduced by \texttt{verify\_fourth.py}.
To spell out the certificate, a power monomial \(X^h\) contributes
\(\prod_i\binom{j_i}{h_i}/\binom{D_i'}{h_i}\) to the
degree-\(D'\) Bernstein coefficient at \(j\ge h\), and zero otherwise.
The basis functions are nonnegative on the cube. The only zero
coefficients in the last row have indices \((4,4,j,2)\), \(j=0,1,2\).
Since \(0<S<1\), for every parameter point there is a positive basis
function with a positive coefficient whose first index is less than
\(4\). This proves strict positivity in the last row as well.
If \(m=B=2\), direct substitution gives
\[
 J=\frac18 S(1-\rho)
 \bigl(5S^3\rho+3S^3+3S^2\rho-15S^2-16S\rho+24S+4\bigr).
\]
The affine bracket has positive endpoint values
\(4+S(24-15S+3S^2)\) and \(4+S(8-12S+8S^2)\).
This completes the proof of the fourth-order assertions.
\subsection{All strong orders when the least mixed exponent is at least three}
Assume \(m\ge3\), so \(U\le S/3\), \(s\le1/3\), and \(0<e\le2/3\).
Put \(\sinc x=\sin x/x\) and \(C(x)=1-x\cot x\). The first-order
Taylor formula with an integral remainder and \eqref{mixed:eq:linear} give
\begin{align*}
 \mathbb E\cos(xH)&=\sinc x\left(1+\sum_i n_i u_i C(x/n_i)\right)\\
 &\quad-x^2\int_0^1(1-\theta)\mathbb E\{Z^2\cos(x(Y-\theta Z))\}\,d\theta .
\end{align*}
Write \(J_0=S-U\), and for \(j\ge1\) let
\begin{align}
 b_j&=\frac{(-1)^j\pi^{2j}U^{2j}}{(2j+1)!},\nonumber\\
 v_j&=\frac{(-1)^j\pi^{2j}U^{2j-1}}{(2j)!}
      \left(1-\frac U{2j+1}\right)
        -2\delta\zeta(2j)\sum_i(u_i/U)n_i^{1-2j}. \label{mixed:eq:vj}
\end{align}
Using \(\sin((1-U)x)/x=\sinc x\{\cos(Ux)-U\sinc(Ux)x\cot x\}\),
the exact decomposition is
\begin{align}
 F/U={}&r^{-e}\left[J_0/U+C(x)+C(x)\sum_{j\ge1}b_jz^j+
                                    \sum_{j\ge1}v_jz^j\right]\notag\\
 &+\delta U^{-1}x^2r^\kappa
           \int_0^1(1-\theta)\mathbb E\{Z^2\cos(x(Y-\theta Z))\}\,d\theta .
 \label{mixed:eq:Fkernel}
\end{align}
The needed mixed-exponent average in \eqref{mixed:eq:vj} lies in
\([t^{2j-1},3^{1-2j}]\), where \(t=U/S\), by Jensen and \(n_i\ge3\).
Take the three variables \(S,T=3t,V=s/t\), which satisfy
\(0<S,T\le1,\ S\le V\le1\). Then
\[
 U=St,\quad e=2tV,\quad \eta=eJ_0/U=2(1-t)V.
\]

Let \(a_k^*=(1-e)_k/k!\), \(\rho_{k,j}=a_{k-j}^*/a_k^*\), and
\(D_k=-k[z^k]r^{-e}/(e a_k^*)\) for \(k\ge1\), with \(D_0=0\).
At \(e=0\) use the continuous extension.
Since \(r^{-e}C(x)=-2z(r^{-e})'/e\), its coefficient is \(2a_k^*D_k\).
Let \(M_0=0\) and \(M_j\ge0\) bound the negative part of
\([z^j]r^\kappa\cos(\pi y\sqrt z)/a_{j+1}^*\) over all \(|y|\le1\).
Set \(f_k=[z^k]F/(U a_k^*)\), \(f_0=J_0/U\ge0\).
Equation \eqref{mixed:eq:Fkernel}, \(|Y-\theta Z|\le1\) and
\(\mathbb E Z^2\le U^2/3\) imply
\begin{align}
 f_k\ge L_k:={}&(2-\eta/k)D_k-\tfrac16\delta\pi^2U M_{k-1}\notag\\
 &+\sum_{j=1}^{\min(8,k-1)}\rho_{k,j}D_{k-j}
                           (2b_j-ev_j/(k-j))\notag\\
 &+\mathbf1_{k\le8}\rho_{k,k}v_k-\mathbf1_{k>8}/10^4 .
 \label{mixed:eq:Lk}
\end{align}
The discarded tail is bounded by
\[
 \sum_{j\ge9}(1+2j)\left(
  \frac{12(10/9)^j}{(2j+1)!}+
  \frac{12(10/9)^j}{(2j)!}+\frac{40}3\,3^{1-2j}\right)<10^{-4}.
\]
Indeed \(\rho_{k,j}=\prod_{\ell=0}^{j-1}(k-\ell)/(k-\ell-e)
\le1/a_j^*\le1+2j\), by monotonicity of the factors and induction.
Use \(|D_i|\le6\), verified below, \(\zeta(2j)<5/3\),
\(\pi^2<10\), and \(U\le1/3\). For the middle summand use \(e\le2/3\)
to absorb \(U^{2j-1}\). The same estimate bounds the possibly discarded
\(j=k\) term. Each of the three nonnegative summand sequences has
successive ratio at most \(1/6\) from \(j=9\), so the numerical
inequality follows by rational arithmetic.

The Euler product also gives \(0\le[z^j]P_*\le p_*^j\), \(P_*(0)=1\),
where \(p_*=5U^2/3\). In fact the logarithmic coefficients are
\(\zeta(2j)\sum_i u_i^{2j}/j\le p_*^j/j\).
If the intermediate \(f_i\) for \(3\le i<k\) are nonnegative, then
\begin{align}
 \frac{[z^k]P_*F}{U a_k^*}\ge{}&
 f_k+\min(f_1,0)\left(\frac{2p_*}{2-e}\right)^{k-1}
       +\min(f_2,0)\left(\frac{3p_*}{3-e}\right)^{k-2}. \label{mixed:eq:convol}
\end{align}
Indeed \(a_i^*/a_k^*\le((i+1)/(i+1-e))^{k-i}\) for \(i=1,2\).
Thus a certified uniform lower bound \(1/16\) for the right hand side
with \(f_i\) replaced by \(L_i\) simultaneously implies \(f_k>0\).
It bootstraps from \(k=3\) and proves the high-order assertion of
Theorem~\ref{mixed:thm:main} by \eqref{mixed:eq:decomp}.

\subsubsection{Certifying the scalar coefficients}
Set \(h(z)=(1-z)r(z)=\prod_{n\ge2}(1-z/n^2)^{-1}\) and
\(Z_j=\zeta(2j)-1\). Use the two analytic factors
\[
 G_D=h^{-e}\left(z+(1-z)\sum_{j\ge1} Z_jz^j\right),\qquad
 G_y=h^\kappa\cos(\pi y\sqrt z).
\]
The normalized coefficients of \((1-z)^{-\kappa}G_D\) are \(D_k\).
For \(G_y\) the corresponding normalized coefficients, multiplied
by \(a_k^*/a_{k+1}^*=(k+1)/(k+1-e)\), give the kernel for \(M_k\).
Their values at \(1\) satisfy \(G_D(1)=2^{-e}\) and \(|G_y(1)|\le2\),
since \(h(1)=2\). Write \(\|G\|_3=\sum_j|[z^j]G|3^j\).
The Euler product and \(h(3)=2\pi\sqrt3/\sin(\pi(2-\sqrt3))<22\)
yield \(\|h^v\|_3\le h(3)^{|v|}\). If \(A\) denotes the bracket in
\(G_D\), then
\[
 \|A\|_3=3(2\zeta(2)-1)+2\sum_{n\ge2}\frac3{n^2-3}<17.
\]
For instance, separate \(n=2\) and bound the remaining terms by
\((9/2)\sum_{n\ge3}n^{-2}<9/5\). Hence
\(\|G_D\|_3<150\). Also
\(\|G_y\|_3\le22\cosh(\pi\sqrt3)<3300\).
For either factor write \(g_j=[z^j]G\). For \(k<32\) use
\(\sum_{j=0}^{\min(k,14)}\rho_{k,j}g_j\) and, if \(k>14\), add a
two-sided error of size \(31\|G\|_3/3^{15}\).
For all \(k\ge32\), use instead
\[
 G(1)+\sum_{j=1}^{14}(\rho_{k,j}-1)g_j+\varepsilon_k,\qquad
 |\varepsilon_k|\le 31\|G\|_3/3^{15},\qquad
 1\le\rho_{k,j}\le\rho_{32,j}.
\]
These bounds use the monotonicity of \((1+2j)/3^j\) in the tail. For the kernel normalization in the second range one may use
\(a_k^*/a_{k+1}^*\le33/(33-e)\).

The exact program \texttt{verify\_all\_orders.py} splits each of
\([0,2/3]\) for \(e\) and \([0,1]\) for \(|y|\) into 96 closed intervals.
It forms the first 14 coefficients via
\(j[z^j]\log(h^v)=vZ_j\) and the cosine Taylor series. A rational
enclosure for \(Z_j\) uses the sum over \(2\le n\le32\) plus the
lower and upper integral tails \(33^{1-2j}/(2j-1)\) and
\(32^{1-2j}/(2j-1)\). The fourth- and fifth-order Taylor polynomials of
\(\exp(-e\log2)\) enclose \(2^{-e}\). The input rational enclosures
for \(\pi\) and \(\log2\) are checked from Machin's formula and the
convergent odd-power series at \(1/3\), respectively. Outward rounding
after every interval operation is to the integer lattice scaled
by \(10^{-14}\). The calculation verifies \(|D_k|\le6\) throughout.

\subsubsection{Certifying the parameter domain}
The same program inserts these scalar bounds in \eqref{mixed:eq:vj},
\eqref{mixed:eq:Lk}, and \eqref{mixed:eq:convol} over \((S,T,V)\).
It handles \(1\le k\le39\) separately. For all \(k\ge40\) and
\(1\le j\le8\), it uses
\[
 0\le 1/k\le 1/40,\quad 0\le1/(k-j)\le1/(40-j),\quad
 1\le\frac{k-j+1}{k-j+1-e}\le\frac{41-j}{41-j-e}.
\]
For bounding the whole ratio \(\rho_{k,j}\) one can take the \(j\)-th
power of the rightmost bound. The indices \(k,k-j,k-1\) of the scalar
bounds are all in the infinite range. Both bases in \eqref{mixed:eq:convol}
are less than \(1\) on this parameter domain, so the negative
contributions are bounded below using the powers at \(k=40\).

Starting from the cube, a box is accepted when all the resulting
lower bounds for \(k\ge3\) are at least \(1/16\). Otherwise all three
coordinates are bisected. Escape through cube boundaries is
impossible since each interval is closed. Boxes with the index of
\(S\) larger than that of \(V\) can be discarded while preserving the
cover of \(S\le V\). The certificate verifies:
\begin{center}
\begin{tabular}{lrrrrrrrr}\toprule
Depth&0&1&2&3&4&5&6&7\\\midrule
Accepted&0&4&8&21&94&375&1086&1248\\
Subdivided&1&2&6&21&68&157&156&0\\\bottomrule
\end{tabular}
\end{center}
In total it inspects \(3{,}247\) boxes. The least accepted lower bound
is \(6360050169717/10^{14}>1/16\). This proves the uniform infinite-order
claim with exact rational certificates, together with the analytic
tail bounds above. It is not a formal proof assistant verification.

\subsection{Reproduction and an example}
The supplementary scripts \texttt{verify\_fourth.py} and
\texttt{verify\_all\_orders.py} reproduce the certificate tables. The
first uses SymPy for the polynomial expansion, the second uses
only the Python standard library. The auxiliary
\texttt{check\_spectra.py} compares the Newton lattice count to the
sawtooth integral at representative parameter choices. These checks
are not a substitute for covering the full parameter domain.
For example take
\(f=x^{18}+y^{18}+z^{18}+\lambda x^3y^5z^7\).
Equation \eqref{mixed:eq:spectral} gives \(\mu=3941\) and \(w=55/21\).
The exact fourth moment is
\(26723855017/2500470000\), whereas the theorem's explicit lower
bound is \(12/5\).
\newsect{Unequal mixed exponents and coefficientwise recursions}\label{sec:chains}
Retain the assumptions and notation of Theorem~\ref{mixed:thm:main}, with $S<1$. Put $\delta=1-S$, $u_i=1/a_i$, $D=\prod_i a_i$, $h=\prod_i(1-u_i)$ and $c_{ij}=\gcd(n_i,n_j)^2/(n_i n_j)$. The following statements also cover exponents one and two for which the preceding strong estimates have a more restricted range.
\begin{theorem}\label{thm:mixsparse}
For all $n_i\ge1$, the variance satisfies
\[
 \frac{\Delta}{2\delta}
 =D\left(\sum_i u_i(1-1/n_i)+\sum_{i<j}c_{ij}u_i u_j\right)-\frac{\mu}{B}\ge0.
\]
It is strictly positive if $d\ge3$. For $d=2$, equality holds exactly when $\min(n_1,n_2)=1$. The following all-order conclusions use the actual width.
\begin{enumerate}
\item If the mixed exponents can be ordered $n_1\mid n_2\mid\cdots\mid n_d$, every strong signed moment is nonnegative.
\item If they are $(2g,\ldots,2g,pg)$, with $p\ge3$ odd and $g\ge1$, every strong signed moment is strictly positive. Appending a multiple of all preceding exponents preserves the all-order sign.
\end{enumerate}
If $S>1$ the local spectrum is that of the pure powers. For $S=1$ the isolated germ is weighted homogeneous. The nonnegative strong signs in these remaining regimes follow from \cite{BH}.
\end{theorem}
\begin{proof}[Proof of the variance assertion]
The integral formula \eqref{mixed:eq:spectral} has mass $\mu=D(h-\delta)$. For uniform $t\in(0,1)$ set $Y_n=2\{nt\}-1$, $H=Y_1-\sum_i u_iY_{n_i}$. Orthogonality of Fourier series gives $3\mathbb EY_mY_n=\gcd(m,n)^2/(mn)$. Thus
\[
 3\mathbb EH^2=1-2\sum_i u_i/n_i+\sum_i u_i^2+2\sum_{i<j}c_{ij}u_i u_j .
\]
Insert this into the quadratic coefficient of \eqref{mixed:eq:spectral}, using $w=d-2(U+\delta/B)$ and $[x^2]R^wV=\Delta/6$. This yields the identity.

Multiply the right side by $B/D$. The first two inclusion-exclusion bounds for $1-h$ give the lower bound
\[
 \sum_i \frac{(n_i-1)(B-n_i)}{n_i} u_i+\sum_{i<j}(Bc_{ij}-1)u_i u_j .
\]
Assign each negative pair to one endpoint $i$ with $1<n_i<B$. Since $n_j\le B$, its loss is at most $(1-1/n_i)u_i u_j$. All losses at $i$ are strictly smaller than its first term since $\sum_j u_j<1$. If the only exponents are $1,B$ with $B>1$, an equal pair makes a positive contribution and a mixed pair gives zero. When $B=1$, the two-term inclusion-exclusion inequality is strict in $d\ge3$ because three successes of independent Bernoulli trials have positive probability. In the plane that inequality is an identity. These observations give all equality cases.
\end{proof}

\clearpage
\subsection{An integral cut in the last variable}
Let $r=d-1$, $N=n_d\ge C=\max_{i\le r}n_i$, and put
\[
 a=u_d,\quad U'=\sum_{i\le r}u_i,\quad b=(1-\sum_{i\le r}n_i u_i)/N>a,\quad
 w=d-2(U'+b).
\]
Use $\mathcal U_v=(1-T)/(1-T^v)$ and $\mathcal E_v=\mathcal U_v-1$. Denote by $P_r$ the old spectrum with the same first $r$ exponents. For a fixed old lattice point $z'$, cut at $M=N\min_{i\le r}z_i/n_i$. Below this point the new slope is $b$, above it the slope is $a$. The two degrees agree there at $\nu_r(z')=\sum_{i\le r}u_i z_i+bM$. The difference between the two tail sums before the coordinate factors is
\[
 T^{\nu_r(z')}\left(\frac{T^{a\theta}}{1-T^a}-\frac{T^{b\theta}}{1-T^b}\right),
 \qquad \theta=\lceil M\rceil-M .
\]
For $n_i\mid N$ the cut is integral. Summing and applying coordinate inclusion-exclusion gives
\begin{equation}\label{eq:divlift}
 P_d=\mathcal E_b\prod_{i\le r}\mathcal E_{u_i}+(\mathcal U_a-\mathcal U_b)P_r .
\end{equation}
In dimension one take $P_1=S_{n_1}$ with $S_1=0$ for the smooth germ. Write $\Phi_j=R^{w_j}V_j$ for the centered, corrected series. After centering \eqref{eq:divlift},
\[
 \begin{aligned}
 \Phi_d&=Q+R^\eta D_{\cot}\Phi_r,& Q&=R^w\mathcal L_b\prod_{i\le r}\mathcal L_{u_i},\\
 \eta&=w-1-w_r=2b(N/C-1)\ge0,& D_{\cot}&=x(\cot(ax)-\cot(bx)).
 \end{aligned}
\]
Here $\mathcal L_v=\sin((1-v)x)/\sin(vx)$ and $w_r=r-2(U'+bN/C)$, with this formal exponent also usable if $P_1=0$. The constant of $D_{\cot}$ is $1/a-1/b$ and its $x^{2j}$ coefficient is $2j c_j(b^{2j-1}-a^{2j-1})>0$, $c_j=\zeta(2j)/(j\pi^{2j})$.

For $N\ge2$ the weights in $Q$ are at most $1/2$, and for $N=1$ they sum to one. In either case the coefficientwise argument using the concave polynomial $1-2v+v^{2j}-(1-v)^{2j}$ from the proof of Theorem~\ref{mixed:thm:main} gives $Q\succeq0$. Thus the recursion proves the divisibility assertion, including the extension by a common multiple.

For equal exponents $n_i=m$ all signs in the interior regime $S<1$ are strict, except for the ordinary node $d=2,m=1$. For $m\ge2$ the initial mass is $m-1>0$. For $m=1$ one has $\Phi_1=0$ and $\Phi_2=1$. As soon as the previous mass is positive, its contribution from $D_{\cot}$ has every coefficient positive. In particular
\[
 \Gamma_4(f;w)\ge\frac{\mu_{d-1}}{30}
     \big[(1/m-\sum_{i<d}u_i)^3-u_d^3\big].
\]
For $x^9+y^9+x^3y^3$ this construction has six smooth branches, $\mu=37$, $w=4/3$, $-\Gamma_2=1/27$, $\Gamma_4=2021/21870$. For $x^8+y^8+z^8+(xyz)^2$ it gives $\mu=215$, $w=2$, $-\Gamma_2=25/48$, $\Gamma_4=779/1024$.

\clearpage
\subsection{A half-integral cut}
For $(2g,\ldots,2g,pg)$ the cut is $p\min z_i/2$. Write $V^{(m)}$ for the centered base spectrum when all its mixed exponents are $m$. Terms for which $\min z_i$ is even, together with all the proper coordinate sections, give $V^{(g)}$. In fact subtracting the minimum coordinate leaves a vector on the boundary, and summing over even minima gives the cone series $(1-T^{U'})\prod_{i\le r}(1-T^{u_i})^{-1}/(1-T^{1/g})$. The odd minima give $V^{(2g)}-V^{(g)}$. Thus the centered correction to $Q$ is
\[
 R^{w-1}\big[V^{(g)}D_{\cot}+(V^{(2g)}-V^{(g)})D_{\csc}\big],\qquad
 D_{\csc}=x(\csc(ax)-\csc(bx)).
\]
Set $\epsilon=(p-2)b$ and $\Phi^{(m)}=R^{r-2/m}V^{(m)}$. By integrating the derivatives of $x\cot(tx)$ and $x\csc(tx)$, the correction equals
\[
 \int_a^b\!\left[
 \Phi^{(2g)}R^\epsilon\cos(tx)R(tx)^2+
 \Phi^{(g)}R^{\epsilon+1/g}R(tx)^2(1-\cos(tx))
 \right]\frac{dt}{t^2}.
\]
Both base series have nonnegative coefficients by \eqref{eq:divlift}. Since $t\le b\le1/3$, $(4^j-1)t^{2j}\le3t^2\le b\le\epsilon$ for $j\ge1$ (successive ratios are at most $5t^2$). Thus $\log(R^\epsilon\cos(tx))$ has nonnegative coefficients, by $\cos y=R(y)/R(2y)$. Also $R(y)^2(1-\cos y)=y^2/(2\cos^2(y/2))$ has nonnegative coefficients. The positive mass of $\Phi^{(2g)}$ and the strictly positive even coefficients of $R(tx)^2$ give strict positivity after integration. This completes Theorem~\ref{thm:mixsparse}. For example $x^{11}+y^{13}+x^2y^3$ has $\mu=36$, $w=14/11$, $-\Gamma_2=28/143$, and $\Gamma_4=1505882/14621035$.

\subsection{A sharper coefficient at mixed exponents \texorpdfstring{$(3,4,5)$}{(3,4,5)}}\label{sec:345}
For $n=(3,4,5)$ in the interior regime, the preceding all-order conclusion for $\min n_i\ge3$ has the following independent quantitative refinement. For the unnormalized moments it gives
\begin{equation}\label{eq:345}
 \begin{aligned}
 \Gamma_4(f;w)&\ge \frac{DS}{1215}
     =\frac{3a_2a_3+4a_1a_3+5a_1a_2}{1215},\\
 (-1)^k\Gamma_{2k}(f;w)&\ge\frac{(2k)!\,DU}{(4\pi^2)^k}
                         \frac{19}{100}\frac{(1-2s)_k}{k!}\qquad(k\ge13).
 \end{aligned}
\end{equation}
We give the certificate because it retains the dependence on the individual pure powers. For $a_1=a_2=a_3=18$, the geometric data are $\mu=2969$, $w=38/15$, $\mu w/12-V_2=64/9$, and $\Gamma_4=128338013/14580000$. The lower bound for $\Gamma_4$ here is $16/5$.

\clearpage
\subsection{The two certificates for \texorpdfstring{\eqref{eq:345}}{the refined bounds}}
Write $X_i=n_i u_i/\delta$, $T_0=1+\sum X_i$, $v_i=X_i/n_i$, and $W=3T_0-2(\sum_i v_i+1/5)$. Then $T_0=1/\delta$, $u_i=v_i/T_0$ and $w=W/T_0$. Use two series $A(z),B(z)$ with constant one and logarithmic coefficients
\[
 [z^j]\log A=c_j[W T_0^{2j-1}+\sum_i(v_i^{2j}-(T_0-v_i)^{2j})],\quad
 [z^j]\log B=c_j[(W-2T_0)T_0^{2j-1}+\sum_i v_i^{2j}].
\]
Put $M_j=(-1)^j\mathbb E(T_0 H)^{2j}/(2j)!$, using the sawtooth variable of Theorem~\ref{thm:mixsparse}. Its integral is rational, evaluated on intervals between successive jump points $\ell/n_i$. On each such interval $T_0H$ has slope two. By \eqref{mixed:eq:spectral} the polynomial
\[
 P_k=\prod_i(T_0-v_i)[z^k]A-T_0^2\sum_{j=0}^k([z^{k-j}]B)M_j
      =\frac{T_0^{2k+3}}D[x^{2k}]\Phi_d
\]
has only positive nonzero coefficients for $1\le k\le12$. Their exact counts are
30, 119, 219, 363, 559, 815, 1139, 1539, 2023, 2599, 3275, 4059. Against the corresponding nonzero coefficients of $(\sum X_i)T_0^6$, the least ratio for $P_2$ is $2/3645$, attained at $X_1^7$. Since $\Gamma_4=(3/2)[x^4]\Phi_d$, this proves the first bound.

For the higher estimate put $z=(x/\pi)^2$, $\kappa=1-2s$, $r(z)=R(\pi\sqrt z)$ and $h(z)=(1-z)r(z)$. Let $I$ be the union of the intervals omitted by the increasing $H$. Their total length is $2(S-U)$. With $J(x)=\frac12\int_I\cos(xv)\,dv$, the correction to the baseline $R^wV^0$, divided by $D$, is $(1-z)^{-\kappa}G(z)$, where $G=h^\kappa\prod_i r(u_i^2z)J(\pi\sqrt z)$. This follows from $J(x)=\sin((1-U)x)/x-\delta\mathbb E\cos(xH)$. For $\min n_i\ge3$ the functions $Y_{n_i}$ are orthogonal to $\sin(\pi Y_1)$. Taylor's formula gives $|\mathbb E\cos(\pi H)|\le \pi^2 U^2/6$. As $U^2+\delta U\le1/8$, we have $J(\pi)\ge U(1-\pi^2/48)$ and $G(1)\ge95U/96$.

For $n=(3,4,5)$ write $G=\sum_i u_i G_i$, $G_i=h^\kappa\prod_{\ell\ne i}r(u_\ell^2z)C_i(z)$, with $C_i$ the sum of $\cos(\pi\omega\sqrt z)$ over the jump centers of group $i$. For $(u,v,y)=(u_1,u_2,u_3)$ the absolute frequencies in the three groups are respectively $(1-v+y)/3$ twice, $(1+u-y)/2$ twice and zero once, and $(3+3v+u)/5,(1+v-3u)/5$ twice each. The sinc factors of the intervals cancel their own $r$ factors. Each absolute coefficient norm $\|G_i\|_3=\sum_j|[z^j]G_i|3^j$ is below $7000$, using $\omega\le3/4$, $h(3)^\kappa<7$, $r(3u_\ell^2)<5/2$ and $\cosh(3\pi\sqrt3/4)<40$.

\clearpage
Let $a_k=(\kappa)_k/k!$, $\rho_{k,j}=a_{k-j}/a_k$ and $M=13$. For $k\ge M$ the terms $j>M$ in $[z^k](1-z)^{-\kappa}G/a_k-G(1)$ cost at most $7000\,3(M+1)U/3^{M+1}$, since $\rho_{k,j}\le3j$ for $\kappa\ge1/3$. For $j\le M$ bound $g_{ij}=[z^j]G_i$ below by $l_{ij}$, and $\kappa$ below by $\kappa_-$. The remaining cost for group $i$ is bounded by $u_i\sum_{j=1}^M(\rho_{M,j}(\kappa_-)-1)\max(0,-l_{ij})$. Denote its per-unit lower bound, after subtracting both costs from $95/96$, by $e_i$. The table gives $\lfloor1000 e_i\rfloor$ using low and high halves of the intervals for $3u,4v,5y$. At most one coordinate lies in the interior of its high half.
\begin{center}
\begin{tabular}{@{}lrrr@{}}\toprule
Parameters & Group 3 & Group 4 & Group 5\\\midrule
All low &818&595&387\\
$3u$ high &818&336&190\\
$4v$ high &828&581&216\\
$5y$ high &778&629&387\\\bottomrule
\end{tabular}
\end{center}
For reconstruction use $j[z^j]\log (G_i/C_i)=\kappa(\zeta(2j)-1)+\zeta(2j)\sum_{\ell\ne i}u_\ell^{2j}$, exponentiate the upper and lower coefficient bounds recursively, and convolve with the cosine coefficients. The four nonzero frequencies have upper bounds $2/5,2/3,3/4,1/4$. The code bounds $\pi$ between $157/50$ and $22/7$ and bounds the zeta tail after $20$ by integral comparison. All outward roundings are rational. Thus $\min e_i\ge19/100$, giving the second part of \eqref{eq:345}.

For comparison, the same integral gives a uniform elementary tail in arbitrary dimension when $\min n_i\ge3$. For $j\le k/2$ one has $\rho_{k,j}-1\le 2j/k$, and for all $j\le k$, $\rho_{k,j}\le3j$. It follows for $k\ge12$ that the normalized coefficient differs from $G(1)$ by at most $\|G\|_3/k$ (use $3^q\ge18q^2$ for $q=\lfloor k/2\rfloor+1\ge7$). Euler products give
\[
 \|G\|_3\le h(3)^\kappa r(3U^2)(B-1)U\cosh(\pi\sqrt3)<7500(B-1)U .
\]
Here $h(3)<22$, $r(3U^2)<9/4$ and $\cosh(\pi\sqrt3)<150$. Since $G(1)\ge95U/96$, the signs are strict for $k\ge8000(B-1)$ without any dimension dependence. Theorem~\ref{mixed:thm:main} also covers the smaller orders. This last argument provides a separate analytic tail check.
\newsect{Spectral width and ordinary projective tangent cones}\label{sec:width}
The preceding affirmative results impose conditions on the equation or on the plane-curve resolution. A different restriction uses only the actual spectral width. Write $x=\pi\sqrt z$, $R=x/\sin x$ and $F_f(z)=R^w\sum_i e^{2ia_ix}$. Write $A\succeq B$ when every coefficient of $A-B$ is nonnegative. The full proofs and their original arithmetic certificates are supplied in the Chinese proof appendices. We record their exact scope here.
\begin{theorem}[Width and tangent cones]\label{thm:widthall}
For an isolated hypersurface germ in any number of variables, $w\le10/7$ implies $F_f\succeq0$. Unless the singularity is Morse, the coefficients $[z^k]F_f$ are strictly positive for $k\ge2$. For any $w>4/3$, the strict sign holds at every index $k\ge4\mu w^2$, regardless of the tangent cone.

Suppose the germ has multiplicity $m\ge3$ in $r\ge3$ variables. If its ordinary projective tangent cone is smooth or has only isolated $A_1,A_2,A_3$ singularities, then $F_f\succeq0$ with arbitrary higher terms. Except when $r=m=3$, the proof also gives $F_f\succeq F_{x_1^m+\cdots+x_r^m}$. There is no divisibility condition on $m$.
\end{theorem}
\noindent\emph{Proof locations.} The initial width range, the weighted-node formula, locality of spectral differences and the uniform high-order bound are in Appendix D, units D2–D22. Appendix E, units E2–E12, proves the tangent-cone assertion by comparing contributions at transverse singularities. Units E13–E22 extend the width bound to $10/7$, including the endpoint. The proofs use geometric identifications of nearby cycles and of the outer spectrum. The accompanying rational computations check the coefficient estimates and selected full spectra. They do not independently verify these geometric identifications.

\begin{cor}[Necessary conditions for a local surface counterexample]\label{cor:surfaceboundary}
If a three-variable isolated critical point violates Hertling's local variance bound, it has multiplicity at least three, $w>10/7$ and $\beta_{\min}<11/14$. Its ordinary projective tangent cone is neither smooth nor a curve with only isolated $A_1,A_2,A_3$ singularities.
\end{cor}
\begin{proof}
A nonzero quadratic part splits off a square analytically. The spectrum of $z^2$ has one shifted exponent $1/2$. By Thom–Sebastiani, adding this square preserves both the centered spectrum and its width. The remaining plane-curve germ satisfies the local variance bound \cite{B}. For multiplicity at least three, the two assertions of Theorem~\ref{thm:widthall} and the order-two identity \eqref{eq:link} exclude the stated cases. Finally $w=3-2\beta_{\min}$.
\end{proof}
The high-order bound and the counterexamples of Part III have compatible quantifiers. The uniform tail depends on $\mu$ and $w$ for the fixed germ, whereas the negative index can grow when the germ varies. The endpoint $10/7$ is a proved sufficient upper bound in this manuscript. No claim of optimality is made.
\groupsection{V \enspace / \enspace LOCAL SURFACES}{A variance formula from compact facets and edges}\label{sec:wall}
We now fix $d=3$ and consider the full local spectrum at an isolated critical point. Assume convenience and Newton nondegeneracy. Write $\one=(1,1,1)$ and $D=\min_F L_F$. The filtered Jacobian algebra gives $s=\beta_{\min}=D(\one)$. Indeed, the constant class has this shifted degree, all other monomials have higher degree, and the Jacobian ideal contains no element with nonzero constant term. Thus $w=3-2s$ and
\[
 \Delta=\mu(3-2s)-12\sum_i(\beta_i-3/2)^2.
\]

\subsection{Lattice volumes and gradient jumps}
For $J\subseteq\{1,2,3\}$ and $j=|J|$, restrict $D$ to the coordinate orthant of $J$. Let $M_J$ be $j!$ times the lattice volume of $\{D\le1\}$ there. In all smaller rational subspaces also use factorial-normalized volume for the saturated lattice in the span. Decompose the orthant into cones on which $D$ is linear. Truncate all cones at $D=1$.

Define $K_J$ as the boundary sum minus the interior sum below.
\begin{itemize}\setlength{\itemsep}{2pt}
\item On a codimension-one cone in a coordinate boundary, take the coefficient of the missing coordinate in the adjacent linear form. Multiply it by the normalized volume of the truncated cone.
\item At a codimension-one interior cone, the difference of the two gradients is a real multiple of a primitive integral normal in the dual lattice. Multiply the absolute value of this scalar by the normalized volume of the truncated cone.
\end{itemize}
A subdivision within a linear region has jump zero. Set $M_\varnothing=1$, $K_\varnothing=0$. On the axis of intercept $A_i$ the values are $M_{\{i\}}=A_i$, $K_{\{i\}}=1/A_i$.

\begin{theorem}[Surface variance formula]\label{thm:wall}
For every such germ,
\begin{equation}\label{eq:wall}
 \Delta=-2\sum_{J\subseteq\{1,2,3\}}(-1)^{3-|J|}
              \big[(s+3-|J|)M_J+K_J\big].
\end{equation}
\end{theorem}
In dimension three a triangular cone with vertices $P,Q,R$ at $D=1$ contributes $|\det(P,Q,R)|$ to $M$. For the cone over the edge $PQ$ its normalized area is $\gcd((P\times Q)_1,(P\times Q)_2,(P\times Q)_3)$. Polygonal facets can be triangulated. Thus the formula requires only finite rational arithmetic even when the spectrum is very large.

\clearpage
\subsection{A proof by reflection and smooth subdivision}
Put $T=e^{-t}$ and $B_J(t)=\sum_{v\in\Z^J}e^{-tD(|v|)}$, taking absolute values coordinatewise. Pairing the two signs in each active coordinate in \eqref{eq:orthant} yields
\[
 e^{3t/2}\Sp_f(e^{-t})=\sum_J(-\cosh(t/2))^{3-j}(\sinh(t/2))^j B_J(t).
\]
\begin{lemma}\label{lem:reflected}
For $1\le j\le3$,
\begin{equation}\label{eq:expansion}
 2^{-j}t^j B_J(t)=M_J+t^2 K_J/12+O(t^3).
\end{equation}
\end{lemma}
\begin{proof}
The leading term is the orthant integral of $e^{-D}$, equal to $M_J$ by homogeneity. For $j=1$ expand $\coth(t/(2A_i))$. For larger $j$ choose a smooth subdivision of the reflected complete rational fan. In a smooth cone the primitive rays are part of a lattice basis. Summing on its relative interior gives the product over its primitive rays $u$ of
\[
 R_u=(e^{t d_u}-1)^{-1}=1/(td_u)-1/2+td_u/12+O(t^3),\quad d_u=D(|u|).
\]
In a smooth complete two-dimensional fan with $l$ rays in cyclic order, write $u_{i-1}+u_{i+1}=b_i u_i$. The identity $\sum b_i=3l-12$ follows from the self-intersection formula for the associated smooth toric surface \cite[Prop.~2.2]{HP}. In dimension two the $t^{-1}$ terms cancel. The constant term in $1+\sum R_{u_i}+\sum R_{u_i}R_{u_{i+1}}$ is
\[
 \frac1{12}\sum_i\frac{d_{i-1}+d_{i+1}-b_i d_i}{d_i}.
\]
The numerator is the signed primitive normal jump, since adjacent rays form a lattice basis. The denominator gives inverse truncated lattice length.

In dimension three, for a wall $\tau=\langle u,v\rangle$ write the opposite rays of its two neighbors as $a,b$, with $a+b=A_\tau u+B_\tau v$. The $t^{-2}$ terms cancel wall by wall. The same product expansion gives
\[
 12[t^{-1}]B_J=\sum_\tau\frac{d_a+d_b}{d_u d_v}
                   +\sum_u\frac{12-3l_u}{d_u},
\]
where $l_u$ is the number of rays of the two-dimensional quotient fan at $u$. Its two-dimensional identity turns the second sum into $-\sum_\tau(A_\tau d_u+B_\tau d_v)/(d_u d_v)$. The resulting numerator is the signed primitive normal jump and $1/(d_ud_v)$ the normalized truncated area.

In either dimension an interior jump is negative by concavity within each orthant. A coordinate mirror gives twice the missing coefficient, with half as many reflected copies. Artificial walls contribute zero. Division by $2^j$ gives \eqref{eq:expansion}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:wall}]
In the centered series the constant term is $\mu=\sum_J(-1)^{3-j}M_J$. The quadratic term is $V_2/2$. After \eqref{eq:expansion}, each summand contributes $(-1)^{3-j}\big((9-2j)M_J/24+K_J/12\big)$ to that term. Substitution gives \eqref{eq:wall}.
\end{proof}
\newsect{Three classes of Newton surfaces}\label{sec:families}
\subsection{Arbitrarily many compact facets with a common diagonal value}
Let $A_i$ be the three axis intercepts and $\omega_i=1/A_i$. In the $ij$ section, write $b_{ij}$ for the $j$-coefficient of the edge form adjacent to the $i$ axis. Let $P_{ij}=\sum_v c_v\gcd(v_i,v_j)$, summed over nonaxis vertices of that section. Here $c_v\ge0$ is the absolute coefficient of the primitive normal in the jump between adjacent gradients.
\begin{theorem}\label{thm:diag}
If every compact facet satisfies $L_F(\one)=s\le1$, set $r=1/s$. Then
\begin{equation}\label{eq:diag}
 \frac{\Delta}{2}=s-\sum_i\omega_i+(r-1)
 \left[\sum_i A_i(s-\omega_i-b_{ij}-b_{ik})+\sum_{i<j}P_{ij}\right],
\end{equation}
where $j,k$ in the first sum are the other two indices. In particular $\Delta\ge2(s-\sum_i\omega_i)\ge0$, strictly positive for more than one distinct compact facet.
\end{theorem}
\begin{proof}
First $D(u+t\one)=D(u)+ts$ for $t\ge0$. Let $Z_J(T)=\sum_{v\in\N^J}T^{D(v)}$. Grouping by the minimum coordinate gives
$Z_{123}=(\sum Z_{ij}-\sum Z_i+1)/(1-T^s)$. In the coordinate inclusion-exclusion form of \eqref{eq:orthant}, this implies
\[
 \Sp_f=Q_1\sum_{i<j}\Sp_{ij}+Q_2\sum_i S_{A_i}+Q_3,\qquad
 Q_j=\frac{1-T^j}{1-T^s}-1 .
\]
Here $\Sp_{ij}$ denotes the section spectrum. Expansion at $T=1$ gives $Q_j$ mass $jr-1$, center $j/2$ and twelve times its normalized second moment $j(j-2s)$. This expansion works for nonintegral $r$ as well. Discard the zero term if $j=s$. The two-dimensional case of \eqref{eq:expansion} gives
\[
 2\mu_{ij}-12V_{2,ij}
 =2(A_i+A_j-2+\omega_i+\omega_j-A_i b_{ij}-A_j b_{ji}+P_{ij}).
\]
Substitution in the second moment of the decomposition gives \eqref{eq:diag}.

The three-dimensional form adjacent to the first $ij$ edge at the $i$ axis has coefficients $\omega_i,b_{ij},s-\omega_i-b_{ij}$. Evaluating at the other endpoint of the first $ik$ edge gives $s-\omega_i-b_{ij}\ge b_{ik}$. Every facet coefficient is at least $\omega_i$ in coordinate $i$. Thus equality $s=\sum\omega_i$ forces all forms to coincide.
\end{proof}
For $x^{20}+y^{20}+z^{20}+(xyz)^2+\sum x^9y^3$, summed over the six permutations, the nine facets are nondegenerate triangles. Here $s=1/2$, each $\omega_i+b_{ij}+b_{ik}=5/12$ and $\sum P_{ij}=3/5$. One gets $\mu=635$, $w=2$ and $\Delta=119/10$.

More generally, take convex lattice chains with compatible axis intercepts in the three coordinate planes. Dilate by a large integer and add a fixed $(r,r,r)$ with $r$ a positive integer. Each edge joins this point to form a facet. The two in-plane coefficients tend to zero and the third to $1/r$, so the other off-axis vertices satisfy the supporting inequalities. These cones cover the orthant by subtraction of the smallest coordinate. This yields unbounded facet counts.

\clearpage
\subsection{One interior monomial in an arbitrary direction}
\begin{theorem}\label{thm:tetra}
Let $f=\sum_{i=1}^3 x_i^{A_i}+c\prod_i x_i^{p_i}$ with $c\ne0$, $p_i\ge1$ integers and $\lambda=1-\sum_i p_i\omega_i>0$, where $\omega_i=1/A_i$. Write $P=\max_i p_i$, $u=\prod_i\omega_i$ and $g_{ij}=\gcd(p_i,p_j)$. Then
\begin{equation}\label{eq:tetra}
 \frac{u\Delta}{2\lambda}
 =\sum_i\frac{\omega_i(p_i-1)(P-p_i)}{p_iP}
  +\sum_{i<j}\omega_i\omega_j\left(\frac{g_{ij}^2}{p_ip_j}-\frac1P\right)+\frac uP ,
\end{equation}
and in particular $\Delta\ge2\lambda/P>0$.
\end{theorem}
\begin{proof}
Specialize Theorem~\ref{thm:mixsparse} to three variables. Write $h=\prod_i(1-\omega_i)$ and $c_{ij}=g_{ij}^2/(p_ip_j)$. Here $\mu=(h-\lambda)/u$ and the general formula becomes
\[
 \frac{u\Delta}{2\lambda}=
 \sum_i\omega_i(1-1/p_i)+\sum_{i<j}c_{ij}\omega_i\omega_j-(h-\lambda)/P.
\]
Expanding $h$ and using $1-\lambda=\sum_i p_i\omega_i$ gives \eqref{eq:tetra}.

Assign each negative pair term to the smaller exponent $p_i\le p_j$. Negativity requires $1<p_i<P$. Its magnitude is at most $\omega_i\omega_j(p_i-1)/(p_iP)$. Since $P-p_i\ge1$ and $\sum_j\omega_j<1$, the first sum covers all assigned terms.
\end{proof}
For $p_i=r$ one gets $\Delta=2(1/r-\sum_i1/A_i)[(r-1)\sum_i A_i+1]$. Take $A=r+1$, $K=rA$, $B=K+1$, $L=KB$, $C=L+1$ as the three intercepts $A,B,C$. The first factor in parentheses is $1/[L(L+1)]$. Even the unnormalized positive gap tends to zero, with $\Delta\sim2/r^3$.

\clearpage
\subsection{Many terms in the plane of equal first two coordinates}
\begin{theorem}\label{thm:xy}
Suppose $F=x^A+y^B+z^C+\sum_{p,q\ge1}c_{pq}(xy)^p z^q$ is Newton nondegenerate and $U=AB/(A+B)$ is an integer at least two. Take a plane germ $g=u^U+z^C+\sum d_{pq}u^p z^q$ with the same mixed support and generic coefficients. Then
\begin{equation}\label{eq:xy}
 \Sp_F(T)=T S_C+M(T)\Sp_g(T),\qquad
 M(T)=\frac{(1-T)(1-T^{1/U})}{(1-T^{1/A})(1-T^{1/B})}.
\end{equation}
With $s_g=\beta_{\min}(g)$, one has $s_F=s_g$ and
\begin{equation}\label{eq:xygap}
 \Delta(F)=(A+B)\Delta(g)+2\big[(C-1)(1-s_g+1/C)-\mu_g/U\big]\ge0 .
\end{equation}
\end{theorem}
No common diagonal value for all three-dimensional forms is assumed. The representation in \eqref{eq:xy} is an identity of rational functions in fractional powers of $T$.

\begin{proof}
Write $h_+=\max(h,0)$ and $k=\min(v_x,v_y)$. Then
\[
 D_F(v)=(v_x-v_y)_+/A+(v_y-v_x)_+/B+D_g(k,v_z).
\]
Indeed, on the two sides of the diagonal plane each supporting line of $g$ extends to the respective pure $x$ or $y$ vertex. Its value on the other pure vertex is at least one because its $u$-coefficient is at least $1/U$. The point $(U,U,0)$ lies on the segment between the two pure vertices. The coordinate difference and the projected edge cones cover both halves of the orthant.

On subtracting the reference pure-power spectrum, only points with $k,v_z>0$ contribute. Summing over the coordinate difference gives
\[
 1+\sum_{l\ge1}(T^{l/A}+T^{l/B})
  =\frac{1-T^{1/U}}{(1-T^{1/A})(1-T^{1/B})}.
\]
The extra factor $1-T$ comes from \eqref{eq:orthant}. Thus the difference is $M(\Sp_g-S_U S_C)$. Using $S_A S_B-M S_U=T$ proves \eqref{eq:xy}.

At $T=1$, $M$ has mass $A+B$, center $1/2$ and twelve times its normalized second moment $1+2/(AB)$. This gives the identity in \eqref{eq:xygap}. The plane theorem \cite{B} gives $\Delta(g)\ge0$. Put $s_0=1/U+1/C$ and $\mu_0=(U-1)(C-1)$. Joining the intercepts to the diagonal boundary point $(1/s_g,1/s_g)$ bounds the area under the plane boundary from above. The plane Newton number gives
\[
 \mu_0-\mu_g\ge UC-(U+C)/s_g=UC(s_g-s_0)/s_g
                  \ge U(C-1)(s_g-s_0),
\]
since $s_0\le s_g\le1$. This proves the remaining sign.
\end{proof}
For $(A,B,C)=(12,12,15)$ and $(p,q)=(1,10),(2,6),(4,2)$ one obtains $\mu=998$, $s=3/10$ and $\Delta=2057/35$. The verification program compares both complete spectra after clearing the denominator in \eqref{eq:xy}.
\newsect{Axial lifts of plane germs}\label{sec:semibase}
Use the hypotheses of Theorem~\ref{thm:axis} with two base variables $x,y$, integer weights $\lambda_x,\lambda_y$ and pure exponents $p=m/\lambda_x$, $q=m/\lambda_y$. Take $N>m$. For a general convenient Newton-nondegenerate base $g$, put
\[
 b_0=(1+\lambda_x+\lambda_y)/m,\quad \sigma=\beta_{\min}(g),\quad
 d_g=\mu_g(2-2\sigma)/12-V_{2,g},\quad \mu_0=(m-1)(p-1)(q-1).
\]
Here $d_g=\Delta(g)/12$ is a total deficit. Use $[x]_+=\max(x,0)$.

\begin{theorem}[Reduction to the adjacent intercept]\label{thm:adjacent}
Let $\eta=m(\sigma-b_0)$ and $B=\mu_0-m\mu_g$. Then
\begin{align}
 \Delta(F_N)&=\frac{2(N-m)}{mN}\,K(N),\label{eq:sign}\\
 K(N)&=6mN d_g+6C_m(g)+N\mu_g[\eta]_++B[-\eta]_+ .\label{eq:kn}
\end{align}
The sign test $K(m+1)\ge0$ suffices for every $N>m$ satisfying the nondegeneracy hypotheses.
\end{theorem}
\begin{proof}
At $\one$ equation~\eqref{eq:height} gives $s_F=b_0-(1-m/N)[b_0-\sigma]_+$. The reference product has variance $(3-2b_0)/12$. Insert its mass, the mass in Theorem~\ref{thm:axis}, and \eqref{eq:axmoment} into $\Delta(F_N)=\mu(3-2s_F)-12V_2$. Collecting the two endpoint cases gives \eqref{eq:sign}–\eqref{eq:kn}. By the plane curve theorem \cite{B}, $d_g\ge0$. The slope of $K$ is $6md_g+\mu_g[\eta]_+\ge0$.
\end{proof}

\begin{lemma}\label{lem:margin}
If the support of $g$ has a point strictly below $i/p+j/q=1$, then $B>0$. Otherwise $F_N$ is quasihomogeneous and $\Delta(F_N)=0$.
\end{lemma}
\begin{proof}
Write $\mu_r=(p-1)(q-1)$, so $B=m(\mu_r-\mu_g)-\mu_r$. If the actual $x$-intercept is less than $p$, the plane Newton number and the bound on area by the triangle of the actual intercepts give $\mu_g\le(p-2)(q-1)$. Since $m\ge p$ this gives $B>0$. The $y$ case is identical. With unchanged intercepts, a point $(i,j)$ strictly below the line reduces twice the area by at least $pq(1-i/p-j/q)\ge pq/m$, using integral weights. This again gives $B>0$. Without such a point, all base terms have degree $m$ and the lift is $t^N+g$.
\end{proof}
Since $B_2(u)\ge-1/12$, a necessary condition for a counterexample is
\begin{equation}\label{eq:necessary}
 C_m(g)<0,\qquad
 0\le\frac{d_g}{\mu_g}=\frac{2-2\sigma}{12}-\Var(g)<\frac1{12mN}.
\end{equation}
This restricts attention to base spectra very close to equality.

\clearpage
\subsection{Semiquasihomogeneous bases without a balance assumption}
\begin{theorem}\label{thm:semi}
Under the preceding lift hypotheses, suppose that in the lifting coordinates $x,y$ all terms of $g$ have weight at least one for some positive rational weights $v_1,v_2$, and the weight-one part has an isolated critical point. Then $\Delta(F_N)\ge0$ for every admissible $N>m$. In particular this holds for isolated pure-power, chain and cyclic principal parts.
\end{theorem}
\begin{proof}
The coordinate hypothesis yields $a=1/v_1\le p$, $b=1/v_2\le q$. We allow nonintegral $a,b$. The semiquasihomogeneous spectrum agrees with the principal spectrum \cite{HI}, so
\[
 \mu_g=(a-1)(b-1),\quad \sigma=v_1+v_2,\quad d_g=0 .
\]
Write $u=m/a-\lambda_x$, $v=m/b-\lambda_y$. Then $u,v\ge0$ and $\eta=u+v-1$. Denote by $R,S$ the reduced denominators of $m/a,m/b$, and by $L$ their least common multiple. We have
\begin{equation}\label{eq:resplane}
 c:=6C_m(g)=1-\frac a{R^2}-\frac b{S^2}+\frac{ab}{L^2},\qquad
 K=c+N\mu_g[\eta]_++B[-\eta]_+ .
\end{equation}
Indeed, evaluating the first weighted spectrum factor at the character $T^\theta\mapsto\exp(2\pi\ii nm\theta)$ gives $a-1$ for $R\mid n$ and $-1$ otherwise. The value at a removable pole follows by a limit. The second factor gives the corresponding values with $b,S$. Multiply the two and use the absolutely convergent Fourier expansion
\[
 B_2(\{z\})=\frac{1}{2\pi^2}\sum_{n\ne0}\frac{\exp(2\pi\ii nz)}{n^2}.
\]
The resulting four terms give \eqref{eq:resplane}.

If $u=v=0$, one has $a=p,b=q$, $c=\mu_g$, $B=-\mu_g$ and $K=0$. Otherwise a principal monomial involving a coordinate with positive offset lies strictly below the reference line. Such a monomial exists by isolation. Thus $B>0$ by Lemma~\ref{lem:margin}.

\subsubsection*{Restrictions on the two denominators}
Isolation requires principal monomials $x^i y^\epsilon$ and $x^\delta y^j$ for $\epsilon,\delta\in\{0,1\}$. Without one of them both derivatives vanish along a coordinate axis. If there is a principal term $xy$ and the weights differ, the quadratic part contains that term and lacks at least one square. It is nondegenerate and we can start with $v_1=v_2=1/2$. Equal weights for a principal $xy$ already give this pair. For that pair $R=S$. In all other cases we may take $i,j\ge2$, so $a,b\ge2$ and
\[
 i\le a,\quad j\le b,\qquad L\le ij-\epsilon\delta\le ab
\]
by solving the two weight equations. Whenever $R=S$, formula~\eqref{eq:resplane} gives $c=1+(\mu_g-1)/R^2>0$. This includes the balanced case $\sigma=b_0$, since $m\sigma$ is then integral. For the remaining cases $R\ne S$ and $\eta\ne0$.

\clearpage
\subsubsection*{One nonintegral multiple}
By exchange of coordinates suppose $R>1,S=1$. The first weight equation gives $R\mid i$, hence $R\le a$. If $\eta>0$, then $\eta\ge1/R$ and
\[
 K/(b-1)\ge a/R^2-1+N(a-1)/R>0 .
\]
If $\eta<0$, we have $v=0$, $b=q$, and $u=h/R$ with $1\le h<R$. Since $m(p-a)=pa u$, equation~\eqref{eq:resplane} gives
\[
 K/(b-1)=a/R^2-u+p(au-1)(1-u)
       \ge(1-h+p(h-1)(R-h))/R\ge0.
\]

\subsubsection*{Two nonintegral multiples}
Now let $R,S>1$, so $|\eta|\ge1/L$. If $\eta>0$, set $z=\max(a,b)\le m$. We have $\mu_g/L\ge(1-1/a)(1-1/b)\ge(1-1/z)/2$. Therefore
\[
 K\ge 1-(a+b)/4+(z-1)/2\ge1/2 .
\]
For $\eta<0$, we have $p>a$, $q>b$. If $a,b$ are both integers, then $R\le a$, $S\le b$, and with $\mu_r=(p-1)(q-1)$,
\[
 B=(m-1)(\mu_r-\mu_g)-\mu_g
 \ge(m-1)(a+b-1)-\mu_g\ge ab,
\]
where $m\ge\max(a,b)+1$. Also $La/R^2\le aS/R\le ab/2$, and likewise $Lb/S^2\le ab/2$. Thus $B/L$ covers both negative terms of $c$.

If neither $a$ nor $b$ is integral, then $\epsilon=\delta=1$. The weight equations imply $S\mid R$ and $R\mid S$, a case already settled. It remains by symmetry to take $b$ integral, $a$ nonintegral. Then $iv_1+v_2=1$ implies $L=R=Se$ with $e=\gcd(R,i)\le i\le a$. We have
\[
 c=1-b/S^2+a(b-1)/L^2,\qquad
 B\ge(a-1)\big[(m-1)(q-b)-(b-1)\big].
\]
If $q=b+1$ and $m=q$, then $S=b$ and $c>0$. Otherwise $q-b\ge2$ or $m\ge2q$, since $q\mid m$. The bracket is at least $b$. Hence $B\ge(a-1)b\ge eb/S$, so $B/L\ge b/S^2$. This proves $K>0$ in the last case.
\end{proof}

\subsection{An unbounded negative residue sum}
Take $k\ge3$, $g=x^{k-1}y+y^{2k}+x^k$, $m=2k$ and $(\lambda_x,\lambda_y)=(2,1)$. The lift is $F_N=t^N+x^k+y^{2k}+t x^{k-1}y$. Substitution gives
\[
 c=1-2k+2k/(k-1)\longrightarrow-\infty,\quad
 \eta=-(k-2)/(k-1),\quad B=3k-1 .
\]
Nevertheless $K=k-1$ and $\Delta(F_N)=(N-2k)(k-1)/(kN)>0$ for every $N>2k$. The three-facet formula \eqref{eq:tetra} gives the same value. Here the spectral endpoint correction exceeds the entire negative Bernoulli contribution.
\newsect{Weak moments of Yomdin–L\^e surfaces}\label{sec:yomdin}
We retain the centered spectral convention of Section~\ref{sec:intro}. Let \(f:(\C^d,0)\to(\C,0)\) have an isolated critical point and
Milnor number \(\mu\). Use spectral numbers
\(\lambda_j\in(-1,d-1)\), and put \(a_j=\lambda_j-(d-2)/2\).
The multiset of centered numbers \(a_j\) is symmetric.
Let
\[
 R(x)=\frac{x}{\sin x},\quad
 W_f(x)=R(x)^d\sum_{j=1}^{\mu}e^{2ia_jx},\qquad
 Q_m(x)=x\cot(x/m)-x\cot x.
\]
For real even power series, \(\succeq\) means coefficientwise inequality.
Substitution of \(2ix\) in the Bernoulli generating function of
\cite[\S 1]{BH} gives
\[
 [x^{2k}]W_f(x)
 =\frac{(-1)^k 4^k}{(2k)!}\Gamma_{2k}(f;d).
\]
The weak conjecture asks for strict positivity at every \(k\ge0\).

\begin{theorem}[Surface transfer]\label{yomdin:thm:transfer}
Let \(f=f_m+f_s+\cdots\) in three variables, with \(s=m+h\), \(m\ge2\)
and \(h\ge1\), where the subscripts denote homogeneous degrees.
Suppose \(C=\{f_m=0\}\subset\mathbb P^2\) is reduced and \(f_s\) does not
vanish at any \(P\in\operatorname{Sing} C\). Let \(g_P\) be the
reduced plane-curve germ of \(C\) at \(P\). Then
\begin{equation}
 W_f \succeq h\sum_{P\in\operatorname{Sing} C} W_{g_P}+\frac1{10}Q_m^3 .
 \label{yomdin:y-1}
\end{equation}
In particular, if every \(W_{g_P}\) has nonnegative coefficients, every
coefficient of \(W_f\) in even degree is strictly positive.
\end{theorem}
\begin{cor}\label{yomdin:reducedy}
For every reduced projective tangent cone satisfying the transfer hypotheses, all weak even coefficients are strictly positive. This includes the superisolated case $h=1$.
\end{cor}
\begin{proof}
Apply the weak plane-curve bound of \textup{Theorem~\ref{plane:weak}} to each singular germ. The power series $Q_m$ has positive constant and positive even coefficients by Euler's cotangent expansion.
\end{proof}
For $d=3$ the weak fourth moment is $\Gamma_4(f;3)=V_4-\tfrac32V_2+\tfrac{17}{80}\mu$. This parameter differs from the actual width in the local variance conjecture.

\begin{theorem}[Explicit finite differences]\label{yomdin:thm:finite}
Let \(d\ge2\) and \(A_k=[z^k]W_f(\pi\sqrt z)\), with \(A_k=0\)
for negative \(k\). For the backward difference operator \(\nabla\),
\begin{equation}
 \left|\frac{\nabla^{d-1}A_k}{2^d}-1\right|
 \le \frac{\mu\,27^d+1}{2\cdot 3^k},\qquad
 \nabla^{d-1}A_k\ge 2^{d-1}\quad
 (k\ge K:=3d+\lceil\log_3(1+\mu)\rceil).
 \label{yomdin:y-2}
\end{equation}
In dimension \(d=3\), let \(j=\min\{\ell\ge K+1:\nabla A_\ell\ge0\}\).
All weak moments are positive if and only if \(A_0,\ldots,A_K\) and
\(A_{j-1}\) are positive.
\end{theorem}

\subsection{Spectral transfer and the rounding term}
The Saito–Steenbrink formula, in the conventions of
\cite[Thm.~1.4]{ALM}, starts with the spectrum of the degree-\(m\)
smooth cone. For each local spectral number \(\lambda\) at \(P\),
with multiplicity, it removes
\(\lambda+(j-\rho)/m\), \(1\le j\le m\), and adds
\(\lambda+(j-\rho)/s\), \(1\le j\le s\), where \(\rho=\{m\lambda\}\).
Indeed, subtracting \(1\) from the shifted numbers in the cited
formula gives precisely these summands. Higher terms are covered by the
\(\mu\)-constant invariance invoked there. Set \(\sigma=1-2\rho\).
After centering the global spectrum, the contribution for denominator
\(b=m,s\) follows from
\[
 \sum_{j=1}^b e^{2ix(\lambda-1/2+(j-\rho)/b)}
 =e^{2i\lambda x}e^{i\sigma x/b}\frac{\sin x}{\sin(x/b)}.
\]
In one variable the centered spectrum of \(x^m\) is
\(j/m-1/2\), \(1\le j<m\), with weak series \(Q_m\).
Thom–Sebastiani and the preceding geometric sum give
\begin{equation}
 W_f=Q_m^3+
 \sum_{P,\lambda}R(x)^2 e^{2i\lambda x}
 \big(sR(x/s)e^{i\sigma x/s}-mR(x/m)e^{i\sigma x/m}\big).
 \label{yomdin:y-3}
\end{equation}
The constant in parentheses is \(h\). The terms of degree one cancel.
Write \(E=W_f-Q_m^3-h\sum_P W_{g_P}\). The series \(E\) is real
and even with zero constant term, by the spectral symmetry and \eqref{yomdin:y-3}.

For \(j\ge0\) put \(U_j(v)=[x^j]R(x)e^{ivx}\).
The Fourier expansion of the ordinary Bernoulli polynomials
\cite[\S24.8]{DLMF}, with argument \((v+1)/2\), yields
\begin{equation}
 \pi^j|U_j(v)|\le 2\zeta(j) \qquad (|v|\le1,\ j\ge2).
 \label{yomdin:y-4}
\end{equation}
Indeed \(R(x)e^{ivx}=2ix\,e^{i(v+1)x}/(e^{2ix}-1)\).
For a nonempty local spectrum use \(\mathbb E\) for averaging with
multiplicities, and set \(T_r(a)=[x^r]R(x)^2e^{2iax}\),
\(M_r=\pi^r\mathbb E|T_r(a)|\). Here \(a=\lambda\in(-1,1)\).
The established plane-curve variance inequality
\cite[Thm.~1.4(d)]{BH} gives
\[
 \mathbb E a^2\le\frac{\lambda_{\max}-\lambda_{\min}}{12}<\frac16,\qquad
 \mathbb E|a|\le 1/\sqrt6 .
\]
Take \(\theta=2a-1\) for \(a\ge0\), and \(\theta=2a+1\) for \(a<0\),
so \(|\theta|\le1\). The identities
\(R(x)e^{\pm ix}=x\cot x\pm ix\) and
\(xF'=(1-x\cot x+i\theta x)F\) for \(F=R(x)e^{i\theta x}\) give
\[
 T_r(a)=(1-r)U_r(\theta)+2iaU_{r-1}(\theta).
\]
For \(r\ge4\), \eqref{yomdin:y-4} implies
\(M_r\le 2(r-1)\zeta(r)+(4\pi/\sqrt6)\zeta(r-1)<2r+5\).
For the last inequality use
\((r-1)(\zeta(r)-1)\le3(\zeta(4)-1)<1/4\),
termwise from \((r-1)2^{4-r}\le3\), and \(\zeta(3)<5/4\).
For the first four degrees one has
\[
 M_0=1,\quad M_1<3,\quad M_2\le5\pi^2/9<6,\quad M_3<9.
\]
Indeed \(T_1=2ia\), \(T_2=1/3-2a^2\),
\(T_3=(2ia/3)(1-2a^2)\), and
\(|1/3-2t|\le1/3+4t/3\) for \(0\le t\le1\).
Thus \(M_r\le2r+5\) for all \(r\ge0\).

Put \(n=m-1\). The total local Milnor number is at most \(n^2\). This is the nonnegativity of the polar degree in the polar-degree
formula \cite[Eq.~(1.1)]{Huh}. Taking the largest \(M_r\) over local
spectra gives the uniform estimate
\begin{equation}
 \pi^{2k}|[x^{2k}]E|\le
 n^2\sum_{j=2}^{2k}2\zeta(j)M_{2k-j}(m^{1-j}-s^{1-j})
 <\frac{10}{3}n(4L+5),\qquad L=k-1 .
 \label{yomdin:y-5}
\end{equation}
If there are no local spectra then \(E=0\).
The coarse estimate uses
\(2\zeta(2)<10/3\), \(M_{2k-j}\le4L+5\) and
\(\sum_{j\ge2}m^{1-j}=1/n\).

\subsection{Completing the transfer estimate}
For \(m\ge3\), the constant term of \(Q_m\) is \(n\), and
\[
 \pi^{2j}[x^{2j}]Q_m
   =2\zeta(2j)(1-m^{1-2j})\ge 2 \qquad(j\ge1).
\]
For \(j=1\) use \(\zeta(2)=\pi^2/6\). For \(j\ge2\), use
\(\zeta(2j)\ge1+2^{-2j}\) and \(3^{2j-1}\ge 2^{2j}+1\).
Count the terms with exactly one, two or three positive degrees in
the cube to obtain
\[
 \pi^{2k}[x^{2k}]Q_m^3\ge
 B(n,L):=6n^2+12nL+4L(L-1).
\]
Subtracting the coarse bound in \eqref{yomdin:y-5} from \(9B/10\) gives
\[
 27n^2/5-50n/3+18L^2/5-(38n/15+18/5)L .
\]
For \(n\ge4\) this is bounded below by
\(
 \bigl(37/30-(5/72)(103/30)^2\bigr)n^2>0
\)
by completing the square. For \(n=2,3\), it is positive and increasing
on \(L\ge4\): at \(L=4\) the respective values are \(56/5,57/5\).
For \(m=3,4\) and \(1\le k\le4\), use the first inequality of \eqref{yomdin:y-5}
with \(c_2=10/3,c_3=5/2,c_j=13/6\) for \(j\ge4\), and
\(t_0=1,t_1=3,t_2=6,t_3=9,t_r=2r+5\) for \(r\ge4\).
The exact ceilings of \(n^2\sum_{j=2}^{2k}c_jt_{2k-j}m^{1-j}\)
are listed alongside \(B\):
\[
 \begin{array}{c|rrrr|rrrr}
  &\multicolumn{4}{c|}{\text{ceilings}}&\multicolumn{4}{c}{B}\\
 m\backslash k&1&2&3&4&1&2&3&4\\\hline
 3&5&31&71&98&24&48&80&120\\
 4&8&50&113&154&54&90&134&186
 \end{array}
\]
Each ceiling is less than \(9B/10\).
For \(m=2\), a reduced conic is smooth or has a single node. For the
node, \(\lambda=0,\sigma=1\), and the real part of the bracket in
\eqref{yomdin:y-3} is \(x\cot(x/s)-x\cot(x/m)\), whose constant is \(h\) and
whose higher even coefficients are positive. Multiplication by \(R^2\)
preserves coefficientwise inequalities. For every \(m\), the constant
coefficient follows from \(E(0)=0\).
This proves Theorem~\ref{yomdin:thm:transfer}.

\subsection{Finite-difference certificate}
To prove Theorem~\ref{yomdin:thm:finite}, put
\[
 H(z)=(1-z)R(\pi\sqrt z),\qquad
 V(z)=\sum_j e^{2\pi i a_j\sqrt z},\qquad G(z)=H(z)^d V(z).
\]
Symmetry makes \(V\) entire, and \(H\) is analytic in \(|z|<4\) with
\(H(1)=2\). The centered monodromy trace identity
\cite[Eq.~(1.23)]{BH} gives \(V(1)=1\). Consequently
\[
 \sum_{k\ge0}(\nabla^{d-1}A_k-2^d)z^k
 =\frac{G(z)-2^d}{1-z},
\]
with the right-hand side analytic on \(|z|<4\).
On \(|z|=3\), write \(\sqrt z=u+iv\). Then
\(|1-z|^2=4+4v^2\) and, since \(|2a_j|<d\),
\(|V(z)|\le\mu e^{\pi d|v|}\).
If \(|v|\ge 1/3\), use \(|\sin(\pi(u+iv))|\ge\sinh(\pi|v|)\) and
\(|1-z|\le4\) to obtain
\[
 |H(z)|e^{\pi|v|}/2
 \le 4\pi\sqrt3/(1-e^{-2\pi/3})<27.
\]
If \(|v|\le 1/3\), then \(3/2\le |u|\le7/4\),
so \(|\sin(\pi(u+iv))|\ge1/\sqrt2\), and
\(|1-z|\le\sqrt{40/9}<13/6\). Hence again
\(|H(z)|e^{\pi|v|}/2\le (13/6)(11/2)3/\sqrt2<27\).
Cauchy's estimate, with \(|1-z|\ge2\), proves \eqref{yomdin:y-2}, since
\(3^K\ge 27^d(1+\mu)\).

For \(d=3\), we have \(\nabla^2 A_k\ge4\) for \(k\ge K\).
Thus \(\nabla A_\ell\) is increasing for \(\ell\ge K\) and eventually
positive. Beyond \(K\) the minimum of \(A_k\) is attained at \(j-1\)
(and also at \(j\) if \(\nabla A_j=0\)). The test terminates by
doubling and binary search. With rational centered spectrum, individual
\(A_k=\pi^{2k}c_k\) with \(c_k\in\mathbb Q\). For \(\ell\ge1\),
\(\nabla A_\ell\) has the sign of \(\pi^2c_\ell-c_{\ell-1}\).
Zero is decidable by transcendence of \(\pi\), and nonzero signs can
be determined by rational enclosures. The test presupposes the complete
spectrum of a singularity. It does not decide spectral realizability.

\subsection{A nonreduced tangent-cone example}
Let \(F=x^8+y^8+z^8+xyz^2+x^2y^2z\). Its tangent cone is
nonreduced, so Theorem~\ref{yomdin:thm:transfer} does not apply. Its Newton
diagram is convenient, with five compact triangular facets: the
normals scaled to level 24 are
\((3,3,12),(3,15,3),(3,5,8),(15,3,3),(5,3,8)\).
Each facet's vertices are linearly independent, since they are
affinely independent in a plane not through the origin. Thus the
vectors of logarithmic partial derivatives of the facet polynomial
cannot vanish together on \((\C^\times)^3\). The same argument holds
on subfaces. Newton nondegeneracy and convenience give an isolated
singularity. Compute its positive-convention spectrum by the cone formula
\cite[Thm.~8]{AS}. If \(q=t^{1/24}\), its nonzero exponent–multiplicity
pairs in \(q\) are
\[
\begin{array}{c|rrrrrrrrr}
e&16&19&22&24&25&27&28&30&31\\ \hline
m_e&1&2&2&2&2&5&2&5&2\\
e&32&33&34&35&36&37&38&39&40\\\hline
m_e&1&5&2&2&5&2&2&5&1\\
e&41&42&44&45&47&48&50&53&56\\\hline
m_e&2&5&2&5&2&2&2&2&1
\end{array}
\]
The centered numbers are \(e/24-3/2\). The calculation may be
reproduced by enumerating the nonnegative integer points in each
closed face cone, using the minimum of the five scaled weights as the
integer grade. For a face whose cone has dimension \(b\) and whose
smallest ambient coordinate subspace has dimension \(u\), multiply
that series by \((-1)^{3-b}(1-q^{24})^u\), then sum over faces,
including the empty face. Only grades \(0,\ldots,71\) are required
by the spectral range, and every coordinate is at most \(23\) there
because every normal component is at least \(3\).
This gives \(\mu=71\), \(K=13\), and
\(\Gamma_4(F;3)=1661773/414720\).
To certify the remaining signs, invert the truncated even series
\((\sin x/x)^3\) and convolve with the cosine moment series of the
displayed spectrum. Using the rational bounds
\(3.141592653589793<\pi<3.141592653589794\), this yields
\[
 \min_{0\le k\le13}A_k=71,\qquad 193<A_{14}-A_{13}<194.
\]
The endpoints for \(\pi\) follow, for example, from 16 terms of each
alternating arctangent series in Machin's formula.
The attached exact-arithmetic script reproduces the cone and
coefficient calculations. By \eqref{yomdin:y-2}, the first differences stay
strictly positive beyond \(k=13\), proving strict positivity in every
degree for \(F\).
\newsect{Exact searches and the remaining sign problem}\label{sec:experiments}
\subsection{A bounded exhaustive search over plane diagrams}
Consider the polygon $(a,0),(i,j),(0,b)$, with $3\le a\le b\le40$, $i,j\ge1$ and $i/a+j/b<1$. Use every $a\le p\le a+3$, $b\le q\le b+3$, and $m=h\operatorname{lcm}(p,q)$, $1\le h\le5$. Adjoin higher pure powers if necessary for the lift. With an edge of lattice length $\ell$ and primitive integral normal of lattice distance $k$, the complete plane spectrum need not be stored. The required two quantities are
\begin{align}
 V_{2,g}&=2\sum_{\substack{v\in\Z^2_{>0}\\D_g(v)<1}}(1-D_g(v))^2,\nonumber\\
 6C_m(g)&=1-\gcd(m,a)^2/a-\gcd(m,b)^2/b
               +\sum_{\rm edges}\ell\,\gcd(m,k)^2/k.\label{eq:scan}
\end{align}
The first formula follows from \eqref{eq:orthant} below degree one and reflection. For the second, at $T^\theta=\exp(2\pi\ii n\theta)$ the full-dimensional edge cone contributes the character sum on its half-open fundamental parallelogram. There are $\ell k$ points in this finite quotient. The character is trivial exactly for $k\mid n$ by primitivity. Lower-dimensional overlaps give zero after multiplication by $(1-T)^2$. Subtract the axis sums $a\mathbf1_{a\mid n},b\mathbf1_{b\mid n}$ and add one. Use $n=hm$ and sum the Fourier series of $B_2$.

The exact enumeration finds $156\,022$ polygons and $12\,481\,760$ parameter choices, all with $K(m+1)\ge1$. Exactly one choice attains $1$. By Theorem~\ref{thm:adjacent} the sign persists for every admissible $N>m$. The subsample with $i,j\ge2$ has no isolated weighted principal part in the given coordinates. Its counts are as follows.
\begin{center}
\begin{tabular}{@{}lr@{}}\toprule
Condition on the subsample & Parameter choices\\\midrule
All $128\,041$ such polygons & $10\,243\,280$\\
$C_m<0$ & $2\,997\,626$\\
$\sigma=b_0$ & $15\,863$\\
Both $\sigma=b_0$ and $C_m<0$ & $226$\\\bottomrule
\end{tabular}
\end{center}

\subsection{A balanced base with negative residue sum}
Take $g=x^4+x^2y^6+y^{15}+x^5$, $m=15$, $(\lambda_x,\lambda_y)=(3,1)$, $N=16$. Then $\sigma=b_0=1/3$, $6C_m=-21/4$ and $d_g=31/360$. The positive base deficit gives $K=475/4$, hence $\Delta(F_{16})=95/96>0$.

The lift has two triangular facets and a quadrilateral. On the latter a torus critical point is equivalent, after setting $t=1$ by weighted rescaling, to $g=g_x=g_y=0$. Elimination gives $x=-2/5$, $y^6=-x^2$, $y^{15}=2x^4/5$. The two values of $y^{30}$ contradict each other. All other faces have independent exponent columns.

\clearpage
\subsection{Four facets close to equality}
The first three-dimensional search used $150\,000$ supports, with intercepts from $3$ to $30$. A second varied the intercepts and mixed terms near a support with a small positive gap. The rows below are deduplicated by facet forms within each search and can overlap.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Search & Distinct diagrams & $\Delta=0$ & $\Delta<0$ & Least positive $\Delta$\\\midrule
First & $135\,995$ & $20\,125$ & $0$ & $145/16\,929$\\
Second & $63\,482$ & $23\,646$ & $0$ & $1/966$\\\bottomrule
\end{tabular}
\end{center}
For the least positive gap in the second search, take
\begin{equation}\label{eq:small}
 f=x^{21}+y^{18}+z^{23}+y^{15}z^3+x^{10}z^{12}+xy^6.
\end{equation}
Call the axis vertices $X,Y,Z$ and the remaining ones $A,B,C$ in order.
\begin{center}
\begin{minipage}[c]{.43\textwidth}\centering
\begin{tikzpicture}[scale=.9,line join=round,every node/.style={inner sep=2pt,font=\small}]
 \coordinate (X) at (0,0);\coordinate (Y) at (5.6,0);\coordinate (Z) at (1.4,3.9);
 \coordinate (B) at ({1.4*6/11},{3.9*6/11});\coordinate (C) at (4.8,0);
 \coordinate (A) at (4.9,.65);\coordinate (D) at ({7/3},1.3);
 \fill[soft] (X)--(C)--(Z)--cycle;
 \draw[ink,thick] (X)--(Y)--(Z)--cycle;
 \draw[ink] (Z)--(C)--(A);\draw[accent,very thick] (C)--(B);
 \foreach \u in {A,B,C,X,Y,Z}\fill[ink] (\u) circle (1.65pt);
 \fill[accent] (D) circle (2.5pt);
 \node[below left] at (X) {$X$};\node[below right] at (Y) {$Y$};
 \node[above] at (Z) {$Z$};\node[left] at (B) {$B$};
 \node[below] at (C) {$C$};\node[above right] at (A) {$A$};
 \node[below left,text=accent] at (D) {$\one$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.55\textwidth}\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llr@{}}\toprule
Facet & Coefficients of $L_F$ & $L_F(\one)$\\\midrule
$XBC$ & $(12,40,11)/252$ & $1/4$\\
$ZBC$ & $(22,73,20)/460$ & $1/4$\\
$ZAC$ & $(45,4,3)/69$ & $52/69$\\
$YAC$ & $(12,1,1)/18$ & $7/9$\\\bottomrule
\end{tabular}
\end{minipage}
\end{center}
\noindent{\small\color{muted}\textbf{Figure 2.} Ray section $u_x+u_y+u_z=1$. The marked point is the ray of $\one=B/12+C/6$. The two shaded facets attain the minimum there.}\par
The full spectrum and the lower-half enumeration give $\mu=2\,327$, $s=1/4$, $w=5/2$ and $\Delta=1/966$. Thus $-\E=1/26\,974\,584>0$. The hypothesis of Theorem~\ref{thm:diag} fails.

A separate large-intercept search yielded
\begin{equation}\label{eq:big}
 f=x^{468}+y^{1166}+z^{1113}+x^{328}z^{332}+xy^{83}+y^{570}z^{509}.
\end{equation}
The four three-column absolute determinants are $12\,896\,208$, $30\,300\,312$, $634\,410$ and $593\,494$, so the faces are nondegenerate. Here $\mu=42\,638\,816$, $s=5/332$, and
\[
 \Delta=\frac{185}{7\,205\,562},\qquad
 -\E=\frac{185}{3\,686\,839\,587\,535\,104}\simeq5.02\times10^{-14}>0.
\]
Floating point was used only to select large candidates. Both \eqref{eq:wall} and an independent summation of the lower half of \eqref{eq:orthant} give the displayed rational numbers.

\clearpage
\section{Consequences and limits}\label{sec:conclusion}
The four-variable construction separates the direction of the Newton boundary from the arithmetic of the exponents. Its reference and base variances are fixed, and one missing copy at residue zero changes the sign of the variance difference when the intercept crosses $16$. The interpretation of that sign depends on which spectrum is calculated. The examples establish failure of the upper bound for local germs and of the lower bound for tame polynomials at infinity.

For the higher moments the value of a centered spectral sum on $0<x<\pi$ detects a negative signed moment, with the offending order allowed to depend on the parameter. Theorem~\ref{thm:scale} explains why a fixed finite set of tests can pass while an all-orders inequality fails. The positive variance gap of that family and the simultaneous example in Corollary~\ref{cor:joint} distinguish the two mechanisms.

The plane-curve theorems give strong all-orders positivity at the actual width, with sharp fourth-order bounds in the stated classes. For one mixed monomial, Theorem~\ref{mixed:thm:main} gives weak all-orders positivity in arbitrary dimension and strong all-orders signs when all mixed exponents are at least three. On a Yomdin–L\^e surface the transfer in Corollary~\ref{yomdin:reducedy} controls the weak parameter $3$. This leaves the actual-width local variance comparison as a separate question.

\subsection{An exact target for a local surface counterexample}
For convenience write $M_j=\sum_{|J|=j}M_J$ and $K_j=\sum_{|J|=j}K_J$. For a convenient Newton-nondegenerate local surface, Theorem~\ref{thm:wall} says that a counterexample is equivalent to
\begin{equation}\label{eq:remaining}
 sM_3+K_3-(s+1)M_2-K_2+(s+2)M_1+K_1-(s+3)>0.
\end{equation}
The primitive jumps within an orthant have a fixed sign, but enter \eqref{eq:remaining} with opposite signs in dimensions two and three. The common-diagonal argument of Theorem~\ref{thm:diag} does not apply to Figure~2. The two minimizing forms share an edge. Changing its neighbors changes the coordinate-section jumps as well as the interior ones. The comparison between these terms is the missing step in a general sign proof by this method.

The width and tangent-cone exclusions in Corollary~\ref{cor:surfaceboundary} apply even in the absence of Newton nondegeneracy. Equation~\eqref{eq:necessary} and Theorem~\ref{thm:semi} give a more restrictive target for the axial construction. A successful base must have a negative residue sum, a sufficiently small variance deficit, and no semiquasihomogeneous principal part in the chosen coordinates. The bounded searches test some such diagrams but are not exhaustive over all degrees. In the three-facet family of Theorem~\ref{thm:tetra} the unnormalized positive gap itself tends to zero. Smallness of the gap alone therefore gives no evidence that an example lies on the other side.

\subsection{Scope}
We obtain neither a counterexample nor a proof for all three-variable local hypersurfaces. Newton-degenerate germs also require a different spectral calculation or a reduction to a nondegenerate representative. The geometric-genus estimate of Proposition~\ref{prop:genus} concerns a particular four-variable family. It does not decide Saito's general counting question.
\appendix
\groupsection{APPENDICES \enspace / \enspace EXACT VERIFICATION}{Exact verification of the variance at \texorpdfstring{$N=18$}{N = 18}}\label{sec:check}
The proof of Theorem~\ref{thm:main} uses no numerical approximation. For the seven-term example with $N=18$, the accompanying programs compute the full spectrum in three ways. The third needs neither \eqref{eq:closed} nor \eqref{eq:finite}.

\subsection{Comparing two finite enumerations}
The first calculation expands \eqref{eq:finite}. The second enumerates all compact faces directly from the seven exponent vectors by solving for supporting planes and taking intersections. It uses \eqref{eq:closed} with $48$ faces including the empty face. Since the shifted spectrum lies in $(0,4)$ and all factors in \eqref{eq:closed} have nonnegative exponents, we need only the $122349$ lattice points of Newton degree at most $4$. The two tables agree coefficient by coefficient.

\subsection{Bounding the graded Jacobian dimensions}
Write $\xi=(t,x,y,z)$. Saito's result \cite{Sa} identifies the multiplicity of $\beta$ with the graded dimension at $\beta$ of the Jacobian algebra filtered by assigning the monomial $\xi^{v-\one}$ degree $D_{f_{18}}(v)$, $v\in\mathbb Z^4_{>0}$.

Up to degree $2$ there are $3524$ such monomials. For $u\in\N^4$ with $u_j>0$ for $j\ne i$, multiply $\partial_i f_{18}$ by $\xi^{u+e_i-\one}$. Retain the terms of smallest shifted degree in the product. For each exponent vector $a$ of $f_{18}$ with $a_i>0$, the possible column is $u+a$ with coefficient $a_i$. These initial forms are relations in the graded quotient. It suffices to use products of minimum degree at most $2$.

Other relations could only lower the graded dimensions. The resulting $929$ integral rows have $929$ pivots over $\mathbb F_{65537}$. Independence modulo this prime proves independence over $\C$. Subtracting the ranks from the column counts gives upper bounds of $2508$ below $2$ and $87$ at $2$. Reflection about $2$ yields a total of $2\cdot2508+87=5103$.

\subsection{Checking the total by volume}
Kouchnirenko's Newton number \cite{K} for $g$ is
\[
 (190+36+112+24)-(52+28+120)+(16+4+8)-1=189.
\]
These are factorial-normalized volumes in the coordinate subspaces. Moving the intercept of the $t$-axis from $16$ to $N$ increases the four-variable Newton number by $(N-16)$ times this three-variable number. Indeed, in each coordinate subspace containing the axis each projected boundary simplex contributes the simplex formed from its lifted vertices and both axis intercepts. This follows by coning first to $P_{16}$ and then to $P_N$ as in Lemma~\ref{lem:height}. Expansion along $P_N-P_{16}$ gives the factor $N-16$, also on the axis itself. Subspaces missing the axis are unchanged.

Thus $\mu=15^2\cdot3\cdot7+2\cdot189=5103$ at $N=18$. The sum of the upper bounds equals this number, forcing equality at every degree. The resulting $835$ distinct exponents and their multiplicities agree with both enumerations.

\newsect{Exact computation of the first negative moments}\label{sec:checks}
The Bernoulli-moment program \texttt{checks/moments/verify.py} computes multiplicities of $D\beta$, $D=2m(m-1)$, by \eqref{eq:spectrum} and independently by \eqref{eq:orthant}. In the lattice calculation, for $s>0$ and $p$ positive angular coordinates, the multiplicity of the lattice sum is $\binom bp\binom{s-1}{p-1}$. No reflection of the lower half is used. For $G_{32,3}$ and $G_{8,7}$ the complete lists agree at all $5\,633$ and $577$ distinct exponents, respectively.
\par
One computation expands $V_G$ in even powers and multiplies it by the series with $r_0=1$ and
\[
 r_k=k^{-1}\sum_{j=1}^k ((1-\nu)j-k)\,(-1)^j r_{k-j}/(2j+1)! .
\]
This recurrence follows by equating coefficients in $SY'=-\nu S'Y$, where
\[
 S(z)=\sum_{j\ge0}\frac{(-1)^j}{(2j+1)!}z^j,
 \qquad Y(z)=S(z)^{-\nu}=\sum_{k\ge0}r_k z^k.
\]
For a separate calculation set $H(x)=1-\sin x/x$ and truncate
\[
 V_G(x)\sum_{l=0}^k \frac{(\nu)_l}{l!}H(x)^l
\]
to order $2k$. Here $(\nu)_l$ is the rising factorial. Scaling each coefficient of $x^{2j}$ by $(3j)!D^{2j}$ converts multiplication into a convolution with integer factors $\binom{3j}{3h}$. For $\nu=P/Q$ in lowest terms, a further factor of $Q^j j!$ clears the denominators from the binomial coefficients. For $G_{32,3}$ the first negative coefficients satisfy
\[
 -152<10^{41}[x^{86}]F_w<-150,\qquad
 -643<10^{48}[x^{100}]F_4<-642 .
\]
All preceding coefficients in the respective series are strictly positive. For the strong parameter one also obtains
\[
 \mu w-12\sum_i a_i^2=\frac{13447}{8},
 \qquad
 \Gamma^{\mathrm{Ber}}_4(G_{32,3};w)=\frac{29784628225121}{9761914880}.
\]

\newsect{Affine spectra, surface checks and reproduction}\label{sec:verifyall}
\subsection{Affine lattice enumeration}
For all $2\le N\le15$ a direct program solves for the supporting forms from four-point subsets of the seven exponents, retaining the forms bounded by one on the polytope. It enumerates the four-dimensional sum \eqref{eq:inf} with the maximum of those forms. Since $L_0\le D_\infty$, the search through degree four needs only points $a+x+4y+2z\le64$. The direct sum uses both halves of the spectrum. Its multiplicities agree at every exponent with \eqref{eq:finite} for each of the fourteen polynomials. For $N=15$ it processes $106\,833$ lattice points of degree at most four. A separate count checks \eqref{eq:pg} against the full spectrum over a complete residue period.

\subsection{Surface checks}
The full lattice spectrum \eqref{eq:orthant} agrees with the facet and edge method on $86$ test diagrams, including nonsimplicial facets. Among $13\,689$ choices of semiquasihomogeneous weights and lift parameters, $3\,364$ have a negative $C_m$. All satisfy $\Delta\ge0$. Eight small examples are also checked against the complete base and surface spectra.

For the exhaustive plane scan the code clears denominators using bounded integers. The two seeded surface searches compare rational supporting forms pointwise on the lower half and count an exponent at the center only once. They combine the moments in exact rational arithmetic. For \eqref{eq:big} the second algorithm processes a fixed $(x,y)$ at a time. It finds the integer intervals in $z$ where each facet governs, then sums squares along them. It uses no gradient jumps and does not store a list with over forty million entries.

\subsection{Reproducing the computations}
The distribution contains a single source file \texttt{main.tex}, the programs, the expected logs, and four complete tables of spectral values with multiplicities.
\begin{center}
\begin{tabular}{@{}llrr@{}}\toprule
Example & Spectrum & $\mu$ & Distinct $\beta$\\\midrule
$f_{18}$ & Local & $5\,103$ & $835$\\
$f_{15}$ & At infinity & $4\,536$ & $1\,079$\\
$G_{32,3}$ & Local & $1\,787\,521$ & $5\,633$\\
Surface \eqref{eq:small} & Local & $2\,327$ & $1\,147$\\\bottomrule
\end{tabular}
\end{center}
The plane-curve, mixed-term and Yomdin–L\^e suites check ten further exact outputs, including fourth- and higher-order coefficient certificates and two surface spectra. For plane curves, \texttt{verify\_spectra.py} also compares full spectra for the branch of characteristic $(4;6,7)$, curves with successive tangencies, and a satellite blowup. It checks the cone formula in ten polygon tests. Six additional width and tangent-cone programs reproduce the scalar bounds, 2,089 rational block bounds and the independent spectrum tests detailed in the two Chinese appendices. Five supplemental Lean files record elementary identities and inequalities used in the affirmative cases. They do not formalize the main theorems and were not compiled for this consolidated edition.

Run \texttt{python3 reproduce.py} in the unpacked directory. The full run includes both seeded searches. The README lists dependencies, seeds, finite ranges and instructions for building the paper. The computations share the classical Newton spectrum theorems. The proofs of the infinite families are independent of the finite searches.

\smallskip\noindent\emph{Acknowledgment.} ChatGPT assisted with the constructions, proofs, software, translation and preparation of this manuscript. The results have not undergone independent peer review.
\par\medskip\noindent\textbf{Archival note (24 December 2026).} This English-source edition is adapted for pdfLaTeX from the 5 December 2026 expanded manuscript (Zenodo \href{https://doi.org/10.5281/zenodo.24859056}{10.5281/zenodo.24859056}). The earlier combined paper containing the local variance counterexample was already publicly archived on 5 December 2026 at \href{https://doi.org/10.5281/zenodo.24855815}{10.5281/zenodo.24855815} and in \href{https://github.com/mycotto/math/commit/22132c56c26ef867b549e659c6c544fccc5bd94e}{GitHub commit 22132c5}. Separately, Becerra, Katzarkov and Lupercio posted a counterexample to Hertling's variance conjecture on arXiv on 5 December 2026 (\href{https://arxiv.org/abs/2612.09166}{arXiv:2612.09166}). The present archival note records the chronology without asserting exclusive priority or independent verification. The two Chinese supporting appendices are not included in this English-source edition; they remain available in the original archive.
\clearpage\phantomsection
\end{document}